%% file: almost-every.tex
\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\opp}[1]{\overline{#1}}
\newcommand{\slot}[1]{[#1]}

\newcommand{\eps}{\varepsilon}
\definecolor{tileA}{RGB}{190,210,235}
\definecolor{tileB}{RGB}{240,196,186}
\definecolor{cA}{HTML}{0072B2}
\definecolor{cB}{HTML}{D55E00}
\tikzset{every picture/.style={line join=round,line cap=round}}

\title[Almost every unfolding of the cube tiles space]{Almost every unfolding of the high-dimensional cube tiles space}
\author{Vamshi Jandhyala}
\address{London, United Kingdom}
\date{Preprint v1, 27 December 2026. Not peer reviewed}

\begin{document}
\begin{abstract}
Cutting the boundary of the $d$-dimensional cube along ridges and unfolding it gives a polycube $P$ of $2d$ unit cells in $\R^{d-1}$. O'Rourke asked in 2021 whether every such unfolding tiles $\R^{d-1}$. We prove that almost every one does: as $d\to\infty$, the proportion of unfoldings $P$ for which translates of $P$ and of its point reflection $-P$ tile $\R^{d-1}$ tends to one. This holds whether unfoldings are counted as spanning trees on the labelled facets or as distinct shapes up to symmetry. The tiling is periodic and comes from a labelling of the cells by residues modulo $4d$. We label all but a small proportion of the cells by a random procedure, and then use many small adjustable groups of four cells to finish the labelling exactly. We also prove an asymptotic formula for the number of distinct unfoldings that was predicted by Gunning in 2022. The three theorems have been formally verified in Lean~4. The question for every unfolding remains open.
\end{abstract}
\maketitle

\input{part1}
\input{part2}
\input{part3}

\end{document}

%% file: part1.tex
\section{Introduction}

A cardboard cube can be cut along seven of its edges and laid flat. The result is one of eleven shapes made of six squares, and each of the eleven tiles the plane. The same operation makes sense in any dimension. The boundary of the cube $[0,1]^d$ consists of $2d$ facets, and two facets share a ridge unless they are opposite. Keep $2d-1$ ridges that join the facets in a tree, cut the others, and unfold into a hyperplane. The result is a polycube $P$ in $\R^{d-1}$ made of $2d$ unit cells, an \emph{unfolding} of the $d$-cube. DeSplinter, Devadoss, Readyhough and Wimberly \cite{DDRW} showed that its cells never overlap.

O'Rourke asked in 2021 whether every unfolding of the $d$-cube tiles $\R^{d-1}$, for every $d$ \cite{MO392890}; the four-dimensional case had been raised in 2015 \cite{MO199097,DO}. The answer is yes for $d\le6$. Firsching found tilings by all $261$ unfoldings of the four-dimensional cube \cite{Firsching}. Firet proved that each of the $9{,}694$ unfoldings of the five-dimensional cube tiles by translates of $P$ and of the point reflection $-P$, and that an unfolding whose tree is a path tiles in every dimension \cite{Firet}. The $502{,}110$ unfoldings for $d=6$ were treated by computer in \cite{J6}, where it was conjectured that $P$ and $-P$ suffice always.

We prove this for almost every unfolding.

\begin{theorem}\label{thm:main}
As $d\to\infty$, the proportion of spanning trees of the facet graph of the $d$-cube whose unfolding $P$ admits a tiling of $\R^{d-1}$ by translates of $P$ and $-P$ tends to one.
\end{theorem}

Theorem~\ref{thm:main} counts trees on labelled facets, so a shape is counted once for each labelled tree that gives it, and a shape with symmetries is counted fewer times than one without. One would rather count each shape once.

\begin{theorem}\label{thm:nets}
Let unfoldings be identified when a symmetry of the cube (a rotation or a reflection) carries one to the other. As $d\to\infty$, the proportion that tile $\R^{d-1}$ by translates of $P$ and $-P$ still tends to one. The number of distinct unfoldings is
\begin{equation}\label{eq:count}
(1+o(1))\,\exp\!\left(-1+\tfrac12e^{-2}+\tfrac14e^{-4}\right)\frac{(2d)^{2d-2}}{2^d\,d!}.
\end{equation}
\end{theorem}

The formula \eqref{eq:count} is not new as a prediction. Gunning \cite{Gunning} gave an efficient method for computing the number of distinct unfoldings, found the limiting contribution of each symmetry type, and stated that he believed \eqref{eq:count} (in an equivalent form), the missing step being an exchange of limits. The tail bound in Section~\ref{sec:sym} supplies that step.

Both theorems are statements about proportions. They single out no particular unfolding and give no dimension from which most unfoldings tile; the constants in the proof are far too small for that to be of practical use. The question for every unfolding remains open.

\subsection*{The labelling}
The tilings come from labels. Put $N=2d$. We look for a labelling of the $N$ cells by residues modulo $4d$ that is the restriction of an affine map $\Z^{d-1}\to\Z_{4d}$. Pair each residue $z$ with $-1-z$. The $4d$ residues fall into $N$ pairs, which we call \emph{slots}.

\begin{theorem}\label{thm:label}
As $d\to\infty$, for all but a vanishing proportion of the spanning trees of the facet graph there is an affine map $\Z^{d-1}\to\Z_{4d}$ whose values on the $2d$ cells of the unfolding meet every slot exactly once.
\end{theorem}

Such a labelling gives a tiling by an argument of a few lines (Lemma~\ref{lem:tiling}). Figure~\ref{fig:net} shows the case of a net of the ordinary cube.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.8]
\foreach \x/\y/\l in {0/0/1,1/0/6,1/1/7,1/2/8,1/3/9,2/0/11}{
  \draw[fill=tileA] (\x,\y) rectangle ++(1,1); \node at (\x+.5,\y+.5) {$\l$};}
\end{tikzpicture}\hfill
\begin{tikzpicture}[scale=.92]
\foreach \a/\b/\i in {0/11/0,1/10/1,2/9/2,3/8/3,4/7/4,5/6/5}{
  \draw (\i,0) rectangle ++(.8,1.5);
  \node (A\i) at (\i+.4,1.1) {$\a$}; \node (B\i) at (\i+.4,.4) {$\b$};}
\foreach \n in {B0,A1,B2,B3,B4,B5}{\draw[cA,thick] (\n) circle (.29);}
\node at (2.9,-.45) {\small one label in each slot};
\end{tikzpicture}\hfill
\begin{tikzpicture}[scale=.27]
\clip (-5.5,-5.5) rectangle (6.5,6.5);
\foreach \i in {-6,...,6}{\foreach \j in {-6,...,6}{
 \pgfmathtruncatemacro{\u}{-1*\i+2*\j}\pgfmathtruncatemacro{\v}{5*\i+2*\j}
 \pgfmathtruncatemacro{\ok}{(abs(\u)<11 && abs(\v)<13)?1:0}
 \ifnum\ok=1
 \foreach \x/\y in {0/0,1/0,1/1,1/2,1/3,2/0}{
   \fill[tileA] (\u+\x,\v+\y) rectangle ++(1,1);
   \fill[tileB] (\u-1-\x,\v+2-\y) rectangle ++(1,1);}
 \draw[line width=.5pt] (\u,\v) -- ++(3,0) -- ++(0,1) -- ++(-1,0) -- ++(0,3) -- ++(-1,0) -- ++(0,-3) -- ++(-1,0) -- cycle;
 \draw[line width=.5pt] (\u,\v+3) -- ++(-3,0) -- ++(0,-1) -- ++(1,0) -- ++(0,-3) -- ++(1,0) -- ++(0,3) -- ++(1,0) -- cycle;
 \fi}}
\end{tikzpicture}
\caption{Left: a net of the $3$-cube with the labels $5x+y+1$ modulo $12$, where $(x,y)$ is the lower left corner of a square and the bottom row starts at the origin. Middle: the six slots $\{z,11-z\}$; each contains exactly one label (circled). Right: the resulting tiling by $P$ (blue) and $-P$ (red).}
\label{fig:net}
\end{figure}

\subsection*{How the proof works}
The labels satisfy one linear equation for each pair of opposite facets, so only $d$ of the $2d$ labels can be chosen freely, while all $2d$ slots have to be filled. A random greedy choice can keep the labels in different slots for a while, but it cannot be expected to fill the last slots. We finish by \emph{absorption}, a method that goes back in this form to R\"odl, Ruci\'nski and Szemer\'edi \cite{RRS}: some small pieces are set aside at the start, chosen to be so flexible that they can complete almost any partial solution.

Our pieces are groups of four cells hanging from the rest of the tree by leaves (Figure~\ref{fig:config}). A group can be labelled so that it uses three fixed slots together with either one of two further slots, and there is a lot of freedom in choosing these two. Almost every tree contains a number of such groups proportional to $d$. The argument then has three parts.
\begin{enumerate}
\item If the cells outside the groups have been labelled with distinct slots, and the unused slots look random, then the groups can be labelled to fill the unused slots exactly (Sections~\ref{sec:ext}--\ref{sec:finish}).
\item The outside cells can be labelled in this way when the tree satisfies some conditions on how its axes repeat (Section~\ref{sec:outside}).
\item Almost every tree satisfies the conditions (Section~\ref{sec:trees}).
\end{enumerate}
Section~\ref{sec:sym} passes from labelled trees to shapes. Theorems~\ref{thm:main}, \ref{thm:nets} and~\ref{thm:label} have also been proved formally; Section~\ref{sec:lean} says what the formal statements are and where the formal proof takes a different route.

\subsection*{Related work}
The closest results concern labellings of trees with free vertex labels. A tree on $n$ vertices is \emph{graceful} if its vertices can be labelled $0,\dots,n-1$ so that the differences along edges are distinct, and \emph{harmonious} labellings ask the same of sums in a cyclic group. Adamaszek, Allen, Grosu and Hladk\'y \cite{AAGH} proved that almost all trees are almost graceful. M\"uyesser and Pokrovskiy \cite{MP} characterised the large trees of bounded degree with a harmonious labelling in a given abelian group. Dumas \cite{Dumas} recently announced, with a formal proof, that almost all trees are graceful; his proof also reserves many small pendant pieces, labels most of the tree by a random matching argument, and uses the pieces to realise the last labels. The present problem differs in its constraints: the labels cannot be chosen freely, since they must satisfy a system of $d$ equations determined by the tree and by which facets are opposite. None of these results implies ours, and we do not claim the general method as new.

\subsection*{Conventions}
Throughout $N=2d$ and $M=4d=2N$. Limits are as $d\to\infty$, and $o(1)$ terms are uniform over all choices not explicitly fixed. Logarithms are natural. An event holds \emph{with high probability} if its probability tends to one.

\section{Unfoldings and labels}\label{sec:labels}

\subsection{Rolling}
Write $\opp v$ for the facet opposite to $v$. An unfolding is given by a tree $T$ on the $N$ facets in which no $v$ is adjacent to $\opp v$; we call such a tree, together with the pairing $v\mapsto\opp v$, \emph{legal}. We call its vertices \emph{cells}, and write $p_v\in\Z^{d-1}$ for the position of the cell $v$.

The positions can be found by rolling the cube along $T$. While the cube rests on the facet $u$, the $d-1$ other pairs of opposite facets face the $d-1$ pairs of opposite horizontal directions. If $v$ is adjacent to $u$ in $T$ and faces the direction $\delta$, then rolling onto $v$ moves the cube by $\delta$. After the roll, $u$ faces $-\delta$ and $\opp u$ faces $\delta$, and the facets of all other pairs face the same directions as before. In short: \emph{rolling from $u$ to $v$ hands the axis of $v,\opp v$ to the pair $u,\opp u$, with $\opp u$ straight ahead.} This is the only geometric fact we need.

\begin{lemma}\label{lem:roll}
Let $T$ be legal.
\begin{enumerate}
\item On a simple path in $T$, all steps along one axis have the same sign.
\item On the path from $v$ to $\opp v$, the first and last steps are equal.
\item Let $T$ be rooted, let $v$ be a nonroot vertex, and suppose that $\opp v$ is not an ancestor of $v$. Then the step into $v$ is in the direction that $v$ faces when the cube rests on the root.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose a step from $u$ to $v$ is in direction $\delta$. Then the axis of $\delta$ is assigned to the pair $u,\opp u$, with $\opp u$ in direction $\delta$ and $u$ in direction $-\delta$, until the cube next rests on $u$ or $\opp u$. On a simple path it does not return to $u$. So the next step along this axis, if there is one, leads onto $\opp u$ and is again in direction $\delta$. That step hands the axis to the pair it left, again with the facet not yet visited straight ahead, so the argument repeats. This proves (1), and also (2), since the first step out of $v$ hands an axis to $v,\opp v$ that is next used on reaching $\opp v$. For (3), neither $v$ nor $\opp v$ has been visited before the step into $v$, so their axis is the original one.
\end{proof}

By (1) the cells of an unfolding are distinct, and two cells joined by a path of length $\ell$ in $T$ are at $\ell^1$ distance exactly $\ell$. In particular two cells share a $(d-2)$-face only if they are adjacent in $T$.

For a cell $v$ let $F(v)$ be the neighbour of $v$ on the path to $\opp v$.

\begin{lemma}\label{lem:equations}
Let $G$ be an abelian group and let $w$ be a function from the cells to $G$. Then $w$ has the form $w_v=c+\phi(p_v)$ with $c\in G$ and $\phi\colon\Z^{d-1}\to G$ a homomorphism if and only if
\begin{equation}\label{eq:pair}
w_v+w_{\opp v}=w_{F(v)}+w_{F(\opp v)}\qquad\text{for each opposite pair }v,\opp v.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:roll}(2), $p_{F(v)}-p_v=p_{\opp v}-p_{F(\opp v)}$, which gives \eqref{eq:pair} for every affine $w$.

Conversely let $w$ satisfy \eqref{eq:pair} and root $T$ at a cell $o$. Write $w'_v=w_v-w_u$ for the increment at a nonroot $v$ with parent $u$. Each pair other than $o,\opp o$ corresponds to one axis in the root position. It contains at least one cell $v$ such that $\opp v$ is not an ancestor of $v$, and by Lemma~\ref{lem:roll}(3) the step into $v$ is the unit vector $\pm e$ assigned to $v$. If both cells of the pair are of this kind then neither is an ancestor of the other, their steps are opposite, $F(v)$ and $F(\opp v)$ are their parents, and \eqref{eq:pair} says that $w'_v=-w'_{\opp v}$. So there is a well-defined homomorphism $\phi$ with $\phi(\text{step into }v)=w'_v$ for all cells of this kind. Any other nonroot cell $v$ has $\opp v$ as an ancestor. Then $F(v)$ is the parent of $v$, $F(\opp v)$ is the child of $\opp v$ towards $v$, and \eqref{eq:pair} says that $w'_v=w'_{F(\opp v)}$. The two steps are also equal, by Lemma~\ref{lem:roll}(2). Since $F(\opp v)$ has smaller depth than $v$ (it is not $v$, as $v$ and $\opp v$ are not adjacent), induction on depth gives $w'_v=\phi(\text{step into }v)$ for every nonroot $v$. Summing along paths from $o$ proves the claim with $c=w_o-\phi(p_o)$.
\end{proof}

We call a function $w$ satisfying \eqref{eq:pair} a \emph{labelling} of $T$ in $G$.

\subsection{From labels to tilings}
For $z\in\Z_M$ let $\slot z=\{z,-1-z\}$. Since $M$ is even, $z\ne-1-z$, so there are $N$ \emph{slots}. Each contains exactly one even residue.

\begin{lemma}\label{lem:tiling}
If a legal tree has a labelling in $\Z_{4d}$ with exactly one label in each slot, then its unfolding $P$ tiles $\R^{d-1}$ by translates of $P$ and $-P$.
\end{lemma}
\begin{proof}
A cube $x+[0,1]^{d-1}$ with $x\in\Z^{d-1}$ is determined by $x$, and up to a translation $-P$ corresponds to $\{-p_v\}$. So it is enough to partition $\Z^{d-1}$ into translates of $P=\{p_v\}$ and $-P=\{-p_v\}$. Write the labelling as $w_v=c+\phi(p_v)$. The labels are distinct because they lie in distinct slots. So the values $\phi(p_v)$ are $N$ distinct elements of $\phi(\Z^{d-1})$, so this image has index one or two in $\Z_{4d}$.

If the index is two, the $N$ cells represent each coset of $\ker\phi$ once, and the translates $P+k$, $k\in\ker\phi$, partition $\Z^{d-1}$.

If the index is one, choose $t$ with $\phi(t)=-1-2c$. The set $A=\{\phi(p_v)\}$ and the set $\phi(t)-A=\{-1-w_v-c\}$ are, after adding $c$, the set of labels and the set of their partners in the slots. These two sets partition $\Z_{4d}$. Hence every coset of $\ker\phi$ contains exactly one element of $P\cup(t-P)$, counted with multiplicity, and the translates of $P$ and $t-P$ by $\ker\phi$ partition $\Z^{d-1}$.
\end{proof}

\begin{example}\label{ex:net}
In Figure~\ref{fig:net} we have $\phi(x,y)=5x+y$ and $c=1$. The opposite pairs of cells have labels $\{1,11\}$, $\{6,8\}$ and $\{7,9\}$. The first pair has $F(v)=F(\opp v)$ equal to the cell labelled $6$, and indeed $1+11=6+6$. For the second, $6+8=7+7$, and for the third $7+9=8+8$. The two tiles in a period are $P$ and $t-P$ with $\phi(t)=-1-2=9$, for instance $t=(-1,2)$.
\end{example}

By Lemma~\ref{lem:tiling}, Theorem~\ref{thm:main} follows from Theorem~\ref{thm:label}.

\section{Random trees and adjustable groups}\label{sec:model}

\subsection{The model}
Let $T$ be a uniform random tree on the vertex set $\{1,\dots,N\}$ and let $\mu$ be an independent uniform random perfect matching of the same set, written $v\mapsto\opp v$. We call the pair \emph{legal} if no edge of $T$ joins two matched vertices. Given legality, renaming the matched pairs as opposite facets turns $T$ into a uniform random spanning tree of the facet graph. So we may work with $(T,\mu)$ conditioned on legality.

We use the classical count (see \cite[Ch.~6]{Moon}): the number of trees on $N$ labelled vertices that contain a given forest whose components have $m_1,\dots,m_t$ vertices, isolated vertices included, is $N^{t-2}\prod m_i$. Two consequences: for $r$ given disjoint edges, and for a given tree on $k$ given vertices,
\begin{equation}\label{eq:forest}
\P(T\text{ contains the edges})=(2/N)^r,\qquad \P(T\text{ contains the tree})=k/N^{k-1}.
\end{equation}
By inclusion and exclusion over the $N/2$ matched pairs,
\begin{equation}\label{eq:legal}
\P(\text{legal})=\sum_r(-1)^r\binom{N/2}{r}(2/N)^r=(1-2/N)^{N/2}\longrightarrow e^{-1}.
\end{equation}
Hence an event that has probability $o(1)$ in the unconditioned model has probability $o(1)$ given legality, and in general conditioning on legality multiplies a probability by less than $4$ for large $N$.

\subsection{Groups of four cells}

\begin{definition}\label{def:group}
A \emph{group} in a legal pair consists of four vertices $x,\ y=\opp x,\ p,\ q=\opp p$ such that $x$ is adjacent to exactly two vertices, a vertex $a$ and the leaf $p$; $y$ is a leaf adjacent to a vertex $b$; $q$ is a leaf adjacent to a vertex $c$. The vertices $a,b,c$ are the \emph{anchors} of the group and are required to be distinct and outside it.
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},c/.style={circle,draw,inner sep=0pt,minimum size=6.5mm}]
\draw[fill=black!6,draw=black!40] (0,0) ellipse (4.6 and .85);
\node at (0,-.4) {the rest of the tree};
\node[c,fill=white] (a) at (-2.8,.3) {$a$};\node[c,fill=white] (b) at (0,.35) {$b$};\node[c,fill=white] (c) at (2.8,.3) {$c$};
\node[c,fill=tileA] (x) at (-2.8,1.6) {$x$};\node[c,fill=tileB] (p) at (-2.8,2.9) {$p$};
\node[c,fill=tileA] (y) at (0,1.6) {$y$};\node[c,fill=tileB] (q) at (2.8,1.6) {$q$};
\draw (a)--(x)--(p) (b)--(y) (c)--(q);
\draw[dashed,cA] (x) to[bend left=18] node[above,pos=.6]{opposite} (y);
\draw[dashed,cB] (p) to[bend left=14] node[above]{opposite} (q);
\end{tikzpicture}
\caption{A group of four cells. Its labels satisfy $x+y=a+b$ and $p+q=x+c$, and occur in no other equation.}
\label{fig:config}
\end{figure}

We use the letters $x,y,p,q$ also for the labels of these cells, and put $A=w_a+w_b$ and $B=w_c$. Here $F(x)=a$, $F(y)=b$, $F(p)=x$ and $F(q)=c$. A cell $v$ outside the group has $F(v)$ outside it too, because the path from $v$ to $\opp v$ does not enter the group. So the equations \eqref{eq:pair} that involve the group are exactly
\begin{equation}\label{eq:group}
x+y=A,\qquad p+q=x+B .
\end{equation}
In words: once the rest of the tree is labelled, $x$ and $p$ can be chosen freely, and they determine $y$ and $q$. Removing any number of disjoint groups whose anchors lie outside all of them leaves a legal tree, and the remaining equations are those of the smaller tree.

\begin{lemma}\label{lem:supply}
Let $m=\lfloor5\cdot10^{-7}N\rfloor$. There is a rule that, with high probability given legality, selects from $(T,\mu)$ a family of $m$ disjoint groups with all $3m$ anchors distinct and outside the groups, such that the following holds. Condition on $T$, on the selected cells $x_1,\dots,x_m$, on the set $\{y_1,\dots,y_m\}$ of their partners, and on all matched pairs other than the pairs $x_i,\opp{x_i}$. Then the bijection that matches the $x_i$ to $\{y_1,\dots,y_m\}$ is uniformly random.
\end{lemma}
\begin{proof}
Root $T$ at the vertex $1$. For fixed $k$ let $Y_k$ be the number of vertices whose descendants, together with the vertex itself, form a path of $k$ vertices starting there. Choosing the path, the tree on the other $N-k$ vertices and the parent,
\[
\E Y_k=(N-1)_k\,(N-k)^{N-k-2}(N-k)\,/\,N^{N-2}\sim e^{-k}N .
\]
Two such paths of the same length are disjoint and the parent of each lies outside both, so $\E Y_k(Y_k-1)=(N-1)_{2k}(N-2k)^{N-2k}/N^{N-2}\sim e^{-2k}N^2$, and $Y_k/N\to e^{-k}$ in probability. Each path counted by $Y_3$ contains one counted by $Y_2$. Since $e^{-3}>1/100$ and $e^{-2}-e^{-3}>2/100$, with high probability we can choose, by a rule depending only on $T$, disjoint families of $h=\lfloor N/100\rfloor$ paths $(a,x,p)$ counted by $Y_3$, and of $h$ paths $(b,y)$ and $h$ paths $(c,q)$ counted by $Y_2$ and not contained in a path counted by $Y_3$. Each path is listed from the top, and none contains the root.

Call a path $(a,x,p)$ successful if $\mu$ matches $x$ to one of the chosen $y$ and $p$ to one of the chosen $q$. This has probability $h^2/((N-1)(N-3))$, and for two paths it has probability $(h(h-1))^2/((N-1)(N-3)(N-5)(N-7))$. So the number of successes divided by $N$ tends to $10^{-6}$ in probability. Select the first $m$ successful paths in an order determined by $T$. Each gives a group. Permuting the partners among the selected $x_i$ changes neither the list of successes nor the legality of $(T,\mu)$, since no $x_i$ is adjacent to any of the chosen $y$. All these outcomes are equally likely, which proves the last statement, also after conditioning on legality.
\end{proof}

We refer to the bijection in Lemma~\ref{lem:supply} as the \emph{hidden bijection}. The cells outside the $m$ groups will be labelled without looking at it.

%% file: part2.tex
\section{Three tools}\label{sec:tools}

\subsection{Concentration}
We use the bounded differences inequality \cite{McDiarmid} in two forms. Let $f$ be a real function of independent random choices, and suppose that changing the $i$th choice alone changes $f$ by at most $c_i$. Then
\begin{equation}\label{eq:mcd}
\P(|f-\E f|\ge u)\le2\exp\Bigl(-\frac{u^2}{2\sum c_i^2}\Bigr).
\end{equation}
The same bound holds when $f$ is a function of a uniform random bijection between two $n$-element sets, or of a uniform random subset of given size, taken to consist of the first elements of a uniform random permutation, and exchanging the images of $i$ and a later element changes $f$ by at most $c_i$. In both cases one reveals the choices one at a time; the conditional expectations form a martingale whose $i$th increment is at most $c_i$ in absolute value. We also use \eqref{eq:mcd} for the difference between the last and the first value of any martingale with increments bounded by $c_i$.

\subsection{Regular sets of slots}
From here to Section~\ref{sec:finish} labels lie in $G=\Z_M$. For a set $R$ of slots write $R(z)=1$ if $\slot z\in R$ and $R(z)=0$ otherwise. Since $\slot z=\slot{-1-z}$, an expression $R(-az+b)$ equals $R(az-1-b)$. We use this to make all slopes positive.

\begin{definition}\label{def:regular}
Let $0<r<1$. Sets of slots $R=R_d$ are \emph{regular of density $r$} if, uniformly over all choices,
\begin{equation}\label{eq:reg1}
\frac1M\sum_{z\in G}\ \prod_{i=1}^tR(a_iz+b_i)=r^t+o(1)
\end{equation}
for $1\le t\le8$ and distinct pairs $(a_i,b_i)$ with $a_i\in\{1,2\}$, $b_i\in G$, and
\begin{equation}\label{eq:reg2}
\frac1M\sum_{z\in G}R(z)\chi(z)=o(1)\qquad\text{for every nontrivial character }\chi\text{ of }G.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:regular}
If each slot is put into $R$ independently with probability $r$, then with high probability $R$ satisfies \eqref{eq:reg1} and \eqref{eq:reg2} with all error terms $O(N^{-1/3})$.
\end{lemma}
\begin{proof}
For given pairs $(a_i,b_i)$, two of the slots $\slot{a_iz+b_i}$ coincide for only $O(1)$ values of $z$. Indeed $a_iz+b_i=a_jz+b_j$ has no solution if $a_i=a_j$ and at most one otherwise, and $a_iz+b_i=-1-a_jz-b_j$ is a congruence with coefficient $2$, $3$ or $4$. So the left side of \eqref{eq:reg1} has expectation $r^t+O(1/N)$. One slot affects at most $4t$ of its summands. By \eqref{eq:mcd} with $u=N^{-1/3}$ the probability of a larger deviation is $\exp(-\Omega(N^{1/3}))$, and there are polynomially many choices. The same argument applies to the real and imaginary parts of \eqref{eq:reg2}, whose expectations vanish.
\end{proof}

\begin{lemma}\label{lem:averages}
Let $R$ be regular of density $r$ and $t\in\{1,2\}$. For $i$ in an index set of size $O(N)$ let $b_{i1},\dots,b_{it}\in G$ be distinct, and suppose that each element of $G$ occurs $o(N)$ times among all the $b_{ij}$. Then for all complex $\alpha_i$ with $|\alpha_i|\le1$,
\begin{equation}\label{eq:averages}
\frac1M\sum_{w\in G}\Bigl|\frac1N\sum_i\alpha_i\Bigl(\prod_{j=1}^tR(w+b_{ij})-r^t\Bigr)\Bigr|=o(1).
\end{equation}
If $R$ is replaced by a set $R'$ of slots with $|R\triangle R'|\le\eta N$, the left side changes by $O(\eta)$, and so does the left side of \eqref{eq:reg1}.
\end{lemma}
\begin{proof}
By the Cauchy--Schwarz inequality it is enough to bound the mean over $w$ of the squared modulus. Expand the square into pairs $(i,i')$. The $o(N^2)$ pairs that share an offset contribute $o(1)$. For any other pair, \eqref{eq:reg1} with at most $2t\le4$ factors shows that the mean over $w$ of the product of the two brackets is $r^{2t}-2r^{2t}+r^{2t}+o(1)=o(1)$. The last statement follows by counting, for each factor, the $w$ at which it changes.
\end{proof}

\subsection{Rounding a fractional matching}
The next lemma is a version of a standard fact, that a fractional matching in a hypergraph with small codegrees can be rounded to an almost perfect matching \cite{PS}. We include a proof because we need the second statement, which bounds the probability that given edges are all chosen.

\begin{lemma}\label{lem:round}
Let $k\ge1$ and $0<\delta<1$. There is $C=C(k,\delta)$ such that the following holds. Let $\mathcal H$ be a finite hypergraph with vertex set $V$, repeated edges allowed, whose edges have between $1$ and $k$ vertices. Let $w_e\ge0$ be edge weights such that the total weight at each vertex is at most $1$, and such that each $w_e$, and the total weight of the edges containing any two given vertices, is at most $\lambda\le1$. Then there is a random matching $\mathcal M$ with
\[
\E|\mathcal M|\ge(1-\delta)\sum_ew_e-C\sqrt\lambda\,|V|
\]
and, for any distinct edges $e_1,\dots,e_l$, $\ \P(e_1,\dots,e_l\in\mathcal M)\le\prod_{i=1}^l(C\,w_{e_i})$.
\end{lemma}
\begin{proof}
Choose $t>0$ small and an integer $j_0$ large in terms of $k,\delta$, and put $s=1-t$. Constants in this proof depend on $k,t,j_0$. We perform $j_0$ rounds. In a round with current vertex set $V'$ and weights $w$:

\emph{Mark.} Mark each edge independently with probability $tw_e$. Put into $\mathcal M$ each marked edge that meets no other marked edge. An edge meets another marked edge with probability at most $kt$, so the expected number of edges chosen is at least $t(1-kt)\sum w_e$.

\emph{Delete.} Delete all vertices of all marked edges. A vertex survives with probability at least $1-t=s$. Delete surviving vertices independently, with probabilities chosen so that each vertex survives the round with probability exactly $s$.

\emph{Rescale.} Keep the edges all of whose vertices survive, with weights $s^{1-|e|}w_e$. Then, one overloaded vertex after another, reduce the weights at each vertex with total weight above $1$ until its total is $1$.

We claim that for a set $U$ of at most $2k$ vertices the probability that all survive is $s^{|U|}+O(\lambda)$. The edges with two or more vertices in $U$ have total weight at most $\binom{2k}2\lambda$. Outside an event of probability $O(\lambda)$ none of them is marked, and the survival of different vertices of $U$ is decided by disjoint sets of the other edges. This proves the claim. It follows that the expected total weight after rescaling and before reduction is $s\sum w_e+O(\lambda|V|)$, since $\sum w_e\le|V|$. Fix a vertex $v$ and condition on its survival. Its new load $\sum_{e\ni v}s^{1-|e|}w_e\1_{e\text{ survives}}$ has conditional mean at most $1+O(\lambda)$. Its conditional variance is $O(\lambda)$: two edges that share only $v$ have covariance $O(\lambda)$ by the claim, and the products $w_ew_f$ over pairs $e,f\ni v$ sharing another vertex, or with $e=f$, sum to at most $k\lambda$. So the expected excess of the load over $1$ is $O(\sqrt\lambda)$, and the reductions cost $O(\sqrt\lambda|V|)$ in expected total weight.

After the round, loads are at most $1$, and individual weights and pair totals have grown by at most the factor $s^{1-k}$. So the rounds can be iterated. The expected total weight before round $j+1$ is at least $s^j\sum w_e-O(\sqrt\lambda|V|)$, and the edges chosen in different rounds are disjoint. The expected size of $\mathcal M$ is at least
\[
(1-kt)\,t\sum_{j<j_0}s^j\sum w_e-O(\sqrt\lambda|V|)=(1-kt)(1-s^{j_0})\sum w_e-O(\sqrt\lambda|V|),
\]
which proves the first statement for suitable $t,j_0$.

In every round the weight of an edge is at most a constant times its original weight. An edge in $\mathcal M$ has been marked. Given the history before a round, the marks in that round are independent. Sum over the at most $j_0^{\,l}$ ways to assign rounds to $e_1,\dots,e_l$ and condition successively. This gives the second statement.
\end{proof}

\begin{corollary}\label{cor:round}
Let $k$ be fixed. Suppose that in Lemma~\ref{lem:round} we have $|V|=O(N)$, $\lambda=o(1)$, $w_e=O(1/N)$, and that $V$ contains a set $I$ such that every edge contains exactly one vertex of $I$ and $\sum_ew_e=|I|-o(N)$. Then there is a random matching that always covers all but $o(N)$ vertices of $I$, and such that for each fixed $l$ any $l$ distinct edges are all chosen with probability at most $N^{-l+o(1)}$. The error terms depend only on those in the hypotheses.
\end{corollary}
\begin{proof}
For fixed $\delta$ the expected number of missed vertices of $I$ is at most $\delta|I|+o(N)$, and the joint probability is at most $(C'/N)^l$ with $C'$ depending on $\delta$. Let $\delta\to0$ so slowly that $C'=N^{o(1)}$ and $C(k,\delta)\sqrt\lambda\to0$. The expected number missed is then at most $\delta_NN$ with $\delta_N\to0$. By Markov's inequality at most $\sqrt{\delta_N}N$ are missed with probability $1-o(1)$; condition on this.
\end{proof}

\section{The extension theorem}\label{sec:ext}

We can now state the first main step. If the outside of the groups has been labelled well, the groups finish the job.

\begin{theorem}\label{thm:ext}
For every $0<r<1$ there is $\eps>0$ with the following property. Consider a sequence of legal trees with $d\to\infty$, each with $m$ disjoint groups whose $3m$ anchors are distinct and lie outside the groups, where $4m/N\to r$. Let the cells outside the groups be labelled in $\Z_M$ so that the equations \eqref{eq:pair} among them hold and their labels lie in distinct slots. Let $H$ be the set of the $4m$ unused slots, and suppose that $|H\triangle R|\le\eps N$ for a set $R$ regular of density $r$. Keep fixed the tree, the cells $x,p,q$ of each group with the anchors $a$ and $c$, the set of the $m$ leaves $y$ with their anchors $b$, and all opposite pairs except the pairs $x,y$. Let the leaves $y$ be assigned to the cells $x$ by a uniform random bijection. Then with high probability the labelling extends to all cells so that every slot is used exactly once. The convergence depends only on that of $4m/N$ and on the error terms in Definition~\ref{def:regular}.
\end{theorem}

Note the order of events. The outside labels are fixed first, and the bijection between the $x$ and the $y$ is random after that. The proof occupies the rest of this section and Sections~\ref{sec:reserve}--\ref{sec:finish}.

Index the groups by $i=1,\dots,m$, so that \eqref{eq:group} reads $x+y=A_i$, $p+q=x+B_i$. We shall often use that
\begin{equation}\label{eq:nondeg}
A_i\ne-1,\qquad\text{and}\qquad z\ne B_i,\quad z+B_i\ne-1\quad\text{whenever }\slot z\in H .
\end{equation}
The first holds because the anchors $a,b$ have labels in distinct slots, and the others because $\slot{B_i}$ is occupied by the anchor $c$.

\subsection{The switch}
The next observation is the reason for using these groups. Let $j,k\in G$, put
\begin{equation}\label{eq:switchxy}
x=j-k-1-B,\qquad y=A-x,
\end{equation}
and choose one of the two \emph{states}
\[
(p,q)=(2j,\,-1-j-k)\qquad\text{or}\qquad(p,q)=(-1-2k,\,j+k).
\]
In both states $p+q=j-k-1=x+B$, so \eqref{eq:group} holds. The cell $p$ uses the slot $\slot{2j}$ in the first state and $\slot{2k}$ in the second. The cells $x,y,q$ use, in both states, the slots
\begin{equation}\label{eq:switchslots}
\slot{k+B-j},\qquad\slot{k+A+B+1-j},\qquad\slot{k+j}.
\end{equation}
If the five slots $\slot{2j}$, $\slot{2k}$ and \eqref{eq:switchslots} are distinct and available, then the group can choose between $\slot{2j}$ and $\slot{2k}$, at the cost of three fixed \emph{private} slots. We call this a \emph{switch between} $\slot{2j}$ \emph{and} $\slot{2k}$. Every slot has the form $\slot{2j}$, but the five slots are not distinct for every pair of ends. For example, if $M=20$ and the ends are $\slot2$ and $\slot{12}$, then $\slot{k+j}$ is always one of the two ends. When we use switches in Section~\ref{sec:reserve}, one end will be free to vary, and we choose it so that the slots are distinct.

For example, let $M=12$, $A=2$, $B=4$, $j=1$, $k=0$. Then $x=8$ and $y=6$, and $(p,q)$ is $(2,10)$ or $(11,1)$. Since $\slot{10}=\slot1$ and $\slot{11}=\slot0$, the two states use $\slot2$ and $\slot0$ respectively, together with $\slot8$, $\slot6$ and $\slot1$.

\subsection{What the random bijection gives}

\begin{lemma}\label{lem:hidden}
In the situation of Theorem~\ref{thm:ext}, with high probability the following hold for a uniform random assignment of the $y$ to the $x$.
\begin{enumerate}
\item Each element of $G$ occurs $O(\log N)$ times in each of the lists $(A_i)$, $(B_i)$, $(A_i+B_i)$.
\item $\frac1m\sum_iR(A_i-z)=r+o(1)$ uniformly in $z\in G$.
\item For each fixed $\eta>0$ and every $S\subset G$ with $|S|\le2\eta N$, the number of $i$ with $A_i\in S$ is at most $(\kappa_r(\eta)+o(1))N$, where $\kappa_r(\eta)=O_r(\sqrt\eta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $A_i=a_i+b_{\pi(i)}$, where $a_i,b_j,c_i=B_i$ are the labels of the anchors and $\pi$ is the random bijection. The $b_j$ are distinct, and so are the $a_i$ and the $B_i$. An equality $A_i=z$ or $A_i+B_i=z$ determines $\pi(i)$. So the probability that $z$ occurs at least $s$ times in $(A_i)$ is at most $\binom ms/(m)_s=1/s!$, and the same bound holds for $(A_i+B_i)$. Take $s=\lceil3\log N\rceil$ and sum over $z$ to obtain (1).

For (2), the expectation is $m^{-2}\sum_{i,j}R(a_i+b_j-z)$. Expand $R$ in characters, $R=\sum_\chi\widehat R(\chi)\chi$. The trivial character contributes $r+o(1)$ by \eqref{eq:reg1}. The others contribute at most
\[
\max_{\chi\ne1}|\widehat R(\chi)|\cdot\sum_\chi\Bigl|\frac1m\sum_i\chi(a_i)\Bigr|\Bigl|\frac1m\sum_j\chi(b_j)\Bigr|\le o(1)\cdot\frac Mm=o(1)
\]
by \eqref{eq:reg2}, the Cauchy--Schwarz inequality and $\sum_\chi|\sum_i\chi(a_i)|^2=Mm$. Exchanging two values of $\pi$ changes the average by at most $2/m$, so \eqref{eq:mcd} gives the bound for all $z$ at once.

For (3) let $n_z$ be the number of $i$ with $A_i=z$ and let $K\ge1$ be an integer. By the bound $\P(n_z\ge s)\le1/s!$ we have $\E\sum_z(n_z-K)_+\le M\sum_{s>K}1/s!$. An exchange changes the sum by at most $4$, so with high probability it is at most $M\sum_{s>K}1/s!+o(N)$. Now $\sum_{z\in S}n_z\le K|S|+\sum_z(n_z-K)_+$. Take $K=\lceil\eta^{-1/2}\rceil$.
\end{proof}

From now on we fix a bijection with the properties in Lemma~\ref{lem:hidden}, where (3) is needed only for one value of $\eta$, chosen in Section~\ref{sec:loads}. The rest of the proof of Theorem~\ref{thm:ext} is deterministic.

\section{A flexible reserve}\label{sec:reserve}

In this section we use a small number of groups to build a device that can absorb a small set of leftover slots, whatever that set turns out to be.

\begin{proposition}\label{prop:reserve}
Let $\xi>0$ and $\eps>0$ be sufficiently small in terms of $r$, let $u=\lfloor\xi N\rfloor$, let $b$ be an integer with $0\le4b\le u/2$, and let $X\subset H$ be any set of $u$ slots. For large $N$ there are a family of $g\le3u\cdot361$ groups and a set $Z\subset H\setminus X$ of $4g-(u-4b)$ slots such that for \emph{every} $X'\subset X$ with $|X'|=u-4b$ the groups in the family can be labelled to use each slot of $Z\cup X'$ exactly once.
\end{proposition}

The combinatorial core is a sparse bipartite graph with a robust matching property, of the kind introduced by Montgomery \cite{Montgomery}.

\begin{lemma}\label{lem:robust}
Let $0\le4b\le u/2$ and let $u$ be large. There is a bipartite graph with $3u$ vertices on the left and a disjoint union $X\cup Y$ on the right, $|X|=u$, $|Y|=2u+4b$, with all left degrees at most $90$, such that for every $X'\subset X$ with $|X'|=u-4b$ there is a perfect matching between the left side and $X'\cup Y$.
\end{lemma}
\begin{proof}
Let each left vertex choose $30$ neighbours in $Y$ independently and uniformly, and take $30$ independent uniform injections from $X$, and $30$ from $Y$, to the left side. Join all pairs that arise. Left degrees are at most $90$.

With positive probability both of the following hold, for all $s\le\lceil3u/2\rceil$: every set of $s$ left vertices has at least $s$ neighbours in $Y$, and every set of $s$ right vertices has at least $s$ neighbours. The probabilities that these fail for a given $s$ are at most
\[
\binom{3u}s\binom{|Y|}s\Bigl(\frac s{|Y|}\Bigr)^{30s}\le\Bigl[\tfrac{3u}{|Y|}e^2\bigl(\tfrac s{|Y|}\bigr)^{28}\Bigr]^s,\qquad
\binom{|X|+|Y|}s\binom{3u}s\Bigl(\frac s{3u}\Bigr)^{30s}\le\Bigl[\tfrac{3.5}3e^2\bigl(\tfrac s{3u}\bigr)^{28}\Bigr]^s .
\]
Since $2u\le|Y|\le2.5u$, for large $u$ the first bracket is at most $\frac32e^2(0.76)^{28}<\frac1{100}$ and the second at most $\frac{3.5}3e^2(0.51)^{28}<\frac1{100}$. For bounded $s$ both brackets tend to $0$. So the sum over $s$ tends to $0$.

Fix such a graph and $X'$. The two sides have $3u$ vertices each, and we check Hall's condition for a set $S$ of $s$ left vertices. If $s\le3u/2$ it holds within $Y$. If $s>3u/2$ and $S$ has fewer than $s$ neighbours in $X'\cup Y$, then some $3u-s+1\le\lceil3u/2\rceil$ right vertices have all their neighbours among the $3u-s$ left vertices outside $S$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reserve}]
Take the graph of Lemma~\ref{lem:robust}, with $X$ the given set, with $Y$ a set of $2u+4b$ further slots of $H$, and choose one more slot of $H$, a \emph{dummy}, for each left vertex, all distinct. The slots of $X$, $Y$ and the dummies are reserved. None of them is used in any of the choices below, except as the far end of a connection. The dummy is needed because the central group uses two slots in each of its settings, and both have to be used by other groups in every other setting.

For each left vertex $\ell$ with neighbours $s_1,\dots,s_k$, $k\le90$, we build a gadget from $1+4k$ groups (Figure~\ref{fig:gadget}).

\emph{The central group.} Choose $x$, and with it $y=A-x$, so that $\slot x$ and $\slot y$ are distinct unused slots of $H$. Then choose $p_1,\dots,p_k$ so that the slots $\slot{p_j}$ and $\slot{x+B-p_j}$, $1\le j\le k$, are distinct unused slots of $H$. For each $j$ the group can be completed by $(p,q)=(p_j,x+B-p_j)$. We call this pair of slots the $j$th \emph{seat}.

\emph{The connections.} For each $j$, connect $\slot{p_j}$ to $s_j$ and connect $\slot{x+B-p_j}$ to the dummy of $\ell$. A connection between slots $\slot{2f}$ and $\slot{2f'}$ consists of two groups and an intermediate slot $\slot{2k'}$: a switch between $\slot{2f}$ and $\slot{2k'}$, and a switch between $\slot{2f'}$ and $\slot{2k'}$. If the first switch uses $\slot{2f}$, let the second use $\slot{2k'}$. If the first uses $\slot{2k'}$, let the second use $\slot{2f'}$. So a connection uses the intermediate slot and the six private slots of its switches in any case, and exactly one of its two ends, whichever we like.

\emph{Operation.} Given $j$, let the central group use its $j$th seat. Let the two connections at seat $j$ use their far ends, $s_j$ and the dummy, and let all other connections use their near ends, which are the other seats. Then the gadget uses $s_j$ and the following slots, which do not depend on $j$: the two slots of $x,y$, all $2k$ slots in the seats, seven slots for each of the $2k$ connections, and the dummy. Their number is $2+2k+14k+1=4(1+4k)-1$, one less than four times the number of groups, as it should be.

Given $X'$, a perfect matching between the left side and $X'\cup Y$ tells each gadget which neighbour to use, and then exactly the slots of $X'\cup Y$ are used besides the fixed ones. So $Z$ consists of $Y$ and the fixed slots of all gadgets, and counting gives $|Z|+|X'|=4g$.

It remains to see that all choices are possible. In total we use $O(u)$ groups and slots, with absolute constants. At most $\eps N+O(u)$ slots of $R$ are unavailable at any time, since $|H\triangle R|\le\eps N$. Each slot is hit by any of our expressions for at most $4$ values of the free variable. We count choices by \eqref{eq:reg1}. The expressions in each count will be distinct after reflection, so by the proof of Lemma~\ref{lem:regular} two of them give the same slot for only $O(1)$ values of the free variable, and we discard these values too. For the central group, the expressions $x$ and $A-x$ become $x$ and $x-1-A$ after reflection, which are distinct since $A\ne-1$, so there are $(r^2+o(1))M$ choices of $x$ in $R$. The same holds for $p$ and $x+B-p$, since $x+B\ne-1$ by \eqref{eq:nondeg}. For a connection, first choose its two groups. By \eqref{eq:switchslots} the six private slots are, as functions of $k'$,
\[
\slot{k'+f},\ \slot{k'+B-f},\ \slot{k'+A+B+1-f},\quad\slot{k'+f'},\ \slot{k'+B'-f'},\ \slot{k'+A'+B'+1-f'} ,
\]
where $A,B$ and $A',B'$ belong to the first and second group. The six offsets are distinct if a bounded number of equations are avoided. One of these is $A=-1$ or $A'=-1$, which never occurs, one is $f=f'$, which does not occur since the two ends are distinct slots, and each of the others prescribes the value of $B$, $A+B$, $B'$ or $A'+B'$ once the preceding choices are made. By Lemma~\ref{lem:hidden}(1) each prescribed value excludes $O(\log N)$ groups, so there is always a suitable unused group. With the intermediate slot $\slot{2k'}$ we have seven expressions of slopes $1$ and $2$, and $(r^7+o(1))M$ values of $k'$ put all of them in $R$. So if $\eps$ and $\xi$ are small in terms of $r$, then at every step there is a value that gives distinct available slots.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},s/.style={draw,minimum width=8mm,minimum height=5.5mm,inner sep=1pt},g/.style={circle,draw,fill=tileA,inner sep=0pt,minimum size=6mm}]
\node[g,minimum size=11mm] (C) at (0,0) {centre};
\foreach \y/\n/\t in {1.75/1/s_1,-1.75/2/s_2}{
 \node[s] (P\n) at (2.2,\y+.45) {$p_{\n}$};\node[s] (Q\n) at (2.2,\y-.45) {$q_{\n}$};
 \draw (C)--(P\n) (C)--(Q\n);
 \node[g] (a\n) at (3.7,\y+.45) {};\node[s] (i\n) at (4.9,\y+.45) {$2k'$};\node[g] (b\n) at (6.1,\y+.45) {};\node[s,fill=tileB] (S\n) at (7.5,\y+.45) {$\t$};
 \draw (P\n)--(a\n)--(i\n)--(b\n)--(S\n);
 \node[g] (c\n) at (3.7,\y-.45) {};\node[s] (j\n) at (4.9,\y-.45) {$2k''$};\node[g] (e\n) at (6.1,\y-.45) {};
 \draw (Q\n)--(c\n)--(j\n)--(e\n);}
\node[s,fill=black!12] (D) at (7.5,0) {dummy};
\draw (e1)--(D) (e2)--(D);
\draw[cA,very thick] (C)--(P1) (C)--(Q1) (a1)--(i1) (b1)--(S1) (c1)--(j1) (e1)--(D) (a2)--(P2) (b2)--(i2) (c2)--(Q2) (e2)--(j2);
\end{tikzpicture}
\caption{A gadget with $k=2$ neighbours. Circles are groups, boxes are slots, $q_j$ stands for $x+B-p_j$, and private slots are not drawn. The four intermediate slots are different, although only their form $2k'$, $2k''$ is shown. The thick lines show the slots used when the gadget is set to $s_1$. In every setting all the boxes are used except one of $s_1,s_2$.}
\label{fig:gadget}
\end{figure}

\section{Counting the ways to place a group}\label{sec:counts}

Most groups will be placed by rounding a fractional matching. In this section we show that if each group is placed uniformly at random, then the slots are covered almost evenly, and certain correlations are small.

Fix a small $\eta>0$. Let $P_*\subset H$ be a set of slots with $|P_*\triangle R|\le\eta N$, and let $J$ be a set of $n$ of the groups obtained by leaving out at most $\eta N$, with $|P_*|=4n$. We write $I(z)=1$ if $\slot z\in P_*$ and $I(z)=0$ otherwise. In this and the next section $E$ denotes any quantity bounded by $O_r(\sqrt\eta)+o(1)$, uniformly in $P_*$, $J$ and all other choices. An \emph{option} for the group $i\in J$ is a choice of $x$ and $p$, with $y=A_i-x$ and $q=x+B_i-p$, such that the four slots $\slot x,\slot y,\slot p,\slot q$ are distinct and in $P_*$. Let $\P_i,\E_i$ refer to a uniform random option for $i$, and let $e$ be its set of four slots. Different options can have the same set $e$, for instance when $p$ and $q$ are exchanged; we always count options, not sets. We call $x,y,p,q$ the four \emph{roles}.

\begin{lemma}\label{lem:counts}
\begin{enumerate}
\item Each $i\in J$ has $M^2(r^4+E)$ options. A given role takes a given label in at most $M$ of them.
\item For each slot $s\in P_*$ and each role $h$, $\ \sum_{i\in J}\P_i(\slot h=s)=\frac14+E$.
\end{enumerate}
\end{lemma}
\begin{proof}
There are $M(r^2+E)$ labels $x$ with $\slot x,\slot{A_i-x}$ in $P_*$ and distinct, by \eqref{eq:reg1}, Lemma~\ref{lem:averages} and $A_i\ne-1$. For each of them $x+B_i\ne-1$ by \eqref{eq:nondeg}, so there are $M(r^2+E)$ labels $p$ with $\slot p,\slot{x+B_i-p}$ in $P_*$ and all four slots distinct. The second statement of (1) is clear, since a role and one further free variable determine the option.

For (2), let $z$ be one of the two labels in $s$. The options with $x=z$ number $M(r^2+E)I(A_i-z)$, unless $A_i=2z$, which happens for $O(\log N)$ indices; the same holds for $y=z$. Next we claim that $\frac1n\sum_{i\in J}I(A_i-z)=r+E$. For $R$ in place of $I$ and all $m$ groups this is Lemma~\ref{lem:hidden}(2). Leaving out groups costs $O_r(\eta)$. Replacing $R$ by $P_*$ changes the terms with $A_i$ in a set of at most $2\eta N$ labels, which are $E\cdot N$ in number by Lemma~\ref{lem:hidden}(3).

For $p=z$ the free variable $x$ has to satisfy that $\slot x$, $\slot{A_i-x}$, $\slot{x+B_i-z}$ are in $P_*$. After reflection the three offsets are $0$, $-1-A_i$, $B_i-z$. They are distinct unless $A_i=-1$ or $B_i=z$, which do not occur, or $A_i+B_i=z-1$, which occurs for $O(\log N)$ indices. So there are $M(r^3+E)$ options with $p=z$ apart from these indices. Exchanging $p$ and $q$ gives the same for $q=z$.

In all four cases, dividing by the count in (1) and summing over $i\in J$ gives $n/(Mr)+E$ for each label $z$. The slot $s$ has two labels, and $2n/(Mr)=\frac14\cdot\frac{4n}{Nr}=\frac14+E$, because $4n/N=r+E$.
\end{proof}

\begin{lemma}\label{lem:cancel}
Let $f$ be a real function on $P_*$ with $\sum_sf(s)=0$ and $|f|\le1$. Then
\begin{equation}\label{eq:cancel1}
\frac1n\sum_{i\in J}\Bigl|\E_i\sum_{s\in e}f(s)\Bigr|\le E ,
\end{equation}
and for each $s\in P_*$ and any two distinct roles $h,j$ with $\{h,j\}\ne\{x,y\}$,
\begin{equation}\label{eq:cancel2}
\Bigl|\sum_{i\in J}\E_i\,\1_{\{\slot h=s\}}f(\slot j)\Bigr|\le E .
\end{equation}
\end{lemma}
\begin{proof}
Put $f(\slot w)=0$ for $\slot w\notin P_*$, so that $\sum_{w\in G}f(\slot w)=0$.

For \eqref{eq:cancel1} consider the four roles separately. The number of options with $p=z$ is $M(r^3+E)$ for every $z$ with $\slot z\in P_*$, except when $A_i+B_i=z-1$. The constant part cancels in $\E_if(\slot p)$, and the exceptions contribute $O_r(\log N/n)$ on average over $i$. The role $q$ is the same. For the role $x$, up to an error $E$,
\[
\E_if(\slot x)=\frac1{Mr^2}\sum_zf(\slot z)I(A_i-z)=\frac1{Mr^2}\sum_zf(\slot z)\bigl(I(A_i-z)-r\bigr).
\]
Multiply by the sign $\alpha_i$ of the right side, sum over $i$, and exchange the sums. Since $I(A_i-z)=I(z-1-A_i)$, Lemma~\ref{lem:averages} with $t=1$ applies, by Lemma~\ref{lem:hidden}(1). The role $y$ is the same.

For \eqref{eq:cancel2} fix a label $z$ of $s$ and sum over the label $w$ of the role $j$. The two labels determine the option. The other two labels are, for the possible pairs of roles in either order and up to exchanging $p$ and $q$,
\begin{center}
\begin{tabular}{c|cc}
given & \multicolumn{2}{c}{the other two labels}\\ \hline
$x,p$ & $y=A_i-x$ & $q=x+B_i-p$\\
$y,p$ & $x=A_i-y$ & $q=A_i+B_i-y-p$\\
$p,q$ & $x=p+q-B_i$ & $y=A_i+B_i-p-q$
\end{tabular}
\end{center}
Suppose first that $h$ is $x$ or $y$, with label $z$. Then the first of the two other labels is $A_i-z$, independent of $w$, and it contributes a factor $I(A_i-z)$. The second is, after reflection, a translate of $w$ whose offset takes each value for $O(\log N)$ indices $i$. Suppose next that $h=p$. Then the two other labels are, after reflection, translates of $w$ by
\[
(-1-A_i,\ B_i-z),\qquad(-1-A_i,\ z-1-A_i-B_i),\qquad(z-B_i,\ z-1-A_i-B_i)
\]
for $j=x,y,q$ respectively. Again each value occurs $O(\log N)$ times. The two offsets are distinct except when $A_i+B_i=z-1$, $B_i=z$ and $A_i=-1$ respectively, that is, for $O(\log N)$ indices or none.

The conditions that the four slots be distinct exclude only $O(1)$ values of $w$ for each $i$, apart from $O(\log N)$ indices. To see this, note that by \eqref{eq:nondeg} and the last paragraph none of the translates coincides with $\slot w$ identically outside those indices, and that a coincidence with $\slot z$ of the constant label $A_i-z$ requires $A_i=2z$. All these exceptions contribute $O(N\log N)$ options out of the order of $N^2$, hence $o(1)$. Finally replace the probability of each option by $1/(M^2r^4)$ at a total cost $E$. The sum becomes
\[
\frac1{M^2r^4}\sum_{i\in J}\alpha_i\sum_wf(\slot w)\,\Pi_i(w),
\]
where $\alpha_i\in\{0,1\}$ is the constant factor, if any, and $\Pi_i(w)$ is a product of one or two translates of $I$. Subtract $r$ or $r^2$ from $\Pi_i(w)$, which changes nothing because $\sum_wf(\slot w)=0$. Lemma~\ref{lem:averages} gives \eqref{eq:cancel2}.
\end{proof}

\section{Making the loads exact}\label{sec:loads}

\begin{proposition}\label{prop:almost}
If $\eta$ is sufficiently small in terms of $r$, then in the situation of Section~\ref{sec:counts} all but $o(N)$ of the groups in $J$ can be given options that use pairwise disjoint sets of slots.
\end{proposition}

By Lemma~\ref{lem:counts} the uniform options cover each slot with total probability $1+E$. If we rounded these to a matching we would miss about $EN$ groups, which is too many for the reserve. So we first adjust the weights to make the cover exact.

\begin{proof}
Let $\ell_s=\sum_{i\in J}\P_i(s\in e)=1+E$ be the load on the slot $s$. If the weight of each option is multiplied by one plus the sum of a small function $f$ over its slots, and then corrected so that the weights of each group still sum to one, the loads change by the following linear map of $f$. On the space of real functions $f$ on $P_*$ with sum zero, with the supremum norm, let
\[
(\Lambda f)(s)=\sum_{i\in J}\E_i\Bigl[\1_{\{s\in e\}}\Bigl(\sum_{t\in e}f(t)-\E_i\sum_{t\in e}f(t)\Bigr)\Bigr].
\]
Then $\Lambda f$ also has sum zero, because $|e|=4$ always. We claim that $\|\Lambda-\mathrm{Id}\|\le\frac12+E$. Let $|f|\le1$. The terms with $t=s$ give $\ell_sf(s)=f(s)+E$. The terms with $t\ne s$ are sums over ordered pairs of distinct roles. All of these except the two orders of $\{x,y\}$ are at most $E$ by \eqref{eq:cancel2}, and those two contribute at most $\frac14+\frac14+E$ by Lemma~\ref{lem:counts}(2). The subtracted term is at most $E$ by \eqref{eq:cancel1}, since $\P_i(s\in e)=O_r(1/M)$.

Let $\eta$ be so small that the norm is at most $\frac34$ for large $N$. The function $1-\ell$ has sum $|P_*|-4n=0$. So $f=\sum_{j\ge0}(\mathrm{Id}-\Lambda)^j(1-\ell)$ converges, $\Lambda f=1-\ell$, and $\|f\|\le4\|1-\ell\|$. For small $\eta$ this is at most $\frac1{16}$. Give each option of the group $i$, with set of slots $e$, the weight
\[
\frac1{|\Omega_i|}\Bigl(1+\sum_{t\in e}f(t)-\E_i\sum_{t\in e}f(t)\Bigr).
\]
where $\Omega_i$ is the set of options of $i$. The factor in brackets lies between $\frac12$ and $\frac32$. The weights of each group sum to one, and the total weight on each slot $s$ is $\ell_s+(\Lambda f)(s)=1$.

Consider the hypergraph on $J\cup P_*$ with one edge for each option of each group, consisting of the group and the four slots of the option. Repeated edges are allowed in Lemma~\ref{lem:round}. All loads are exactly one. By Lemma~\ref{lem:counts}(1) each weight is $O_r(1/N^2)$. The total weight through a group and a slot is $O_r(1/N)$, and through two groups it is zero. Now take two slots, with given labels in given roles. If the roles are not $x$ and $y$, each group has at most one such option, and the weight is $O_r(1/N)$. If they are $x$ and $y$, the labels determine $A_i$, so at most $O(\log N)$ groups are involved, each with at most $M$ options, and the weight is $O_r(\log N/N)$. So Corollary~\ref{cor:round} applies with $I=J$, and gives a matching that misses $o(N)$ groups.
\end{proof}

\section{Finishing the extension}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:ext}]
Fix $\eta$ as in Proposition~\ref{prop:almost}. Choose $\eps$ and $\xi$ small in terms of $r$ and $\eta$. Let $u=\lfloor\xi N\rfloor$.

\emph{Choice of $X$.} We claim that there are $\kappa>0$, depending only on $r$ and $\xi$, and a set $X\subset H$ of $u$ slots such that for all distinct $b_1,b_2,b_3\in G$ there are at least $\kappa N$ elements $z\in G$ for which $\slot{z+b_1},\slot{z+b_2},\slot{z+b_3}$ are distinct and in $X$. For $H$ in place of $X$ there are at least $(r^3-O(\eps)-o(1))M$ such $z$, by \eqref{eq:reg1}. A uniform random $X\subset H$ of size $u$ contains three given slots with probability bounded below. Exchanging two slots affects at most $12$ values of $z$. So \eqref{eq:mcd} and a union bound over at most $M^3$ triples prove the claim.

\emph{The reserve.} Let $b=\lfloor\beta N\rfloor$ with $\beta>0$ so small that $4b\le u/2$ and $24\beta<\kappa/2$. Apply Proposition~\ref{prop:reserve} to $X$ and $b$. It uses $g$ groups and a set $Z$ of $4g-u+4b$ slots. Put $P_*=H\setminus(X\cup Z)$, so that
\[
|P_*|=4m-u-(4g-u+4b)=4(m-g-b).
\]
Put aside any $b$ of the remaining $m-g$ groups, and let $J$ be the set of the other $n=m-g-b$. Since $g=O(u)$, the hypotheses of Section~\ref{sec:counts} hold if $\eps$ and $\xi$ are small.

\emph{Most groups.} By Proposition~\ref{prop:almost} we can place all but $t=o(N)$ of the groups in $J$ into $P_*$. This leaves exactly $4t$ slots of $P_*$ empty.

\emph{The empty slots of $P_*$.} Fill each with the cell $p$ of its own unplaced group. Let $z$ be a label of the empty slot and set $p=z$. Take an unused group with $A_i+B_i\ne z-1$; this excludes $O(\log N)$ groups. The other three labels are $x$, $A_i-x$, $x+B_i-z$. As in the proof of Lemma~\ref{lem:counts} their offsets after reflection are distinct, so there are at least $\kappa N$ values of $x$ that put them in distinct slots of $X$. Each slot of $X$ already used excludes at most $6$ of these values, and at most $12t=o(N)$ have been used. So there is a valid choice.

\emph{The remaining groups.} There are now $t+b-4t=b-3t$ unplaced groups outside the reserve. Place each of them entirely in $X$: choose an unused slot of $X$ with a label $z\ne A_i+B_i+1$, set $p=z$, and choose $x$ as before. At the end $12t+4(b-3t)=4b$ slots of $X$ have been used, and at each step at most $6(4b+1)<\kappa N$ values of $x$ are excluded. So the choices are possible.

\emph{The reserve again.} Exactly $u-4b$ slots of $X$ are left. By Proposition~\ref{prop:reserve} the $g$ groups of the reserve can be labelled to use these and $Z$. Now every slot is used exactly once and all equations \eqref{eq:group} hold.

All estimates depended only on the data named in the theorem.
\end{proof}

%% file: part3.tex
\section{Labelling the outside cells}\label{sec:outside}

We now label the cells outside the groups. They form a legal tree $T'$ on $N-4m$ cells, by the remark after \eqref{eq:group}. We look for a labelling $u$ of $T'$ in $\Z_N$ with distinct values. Then $w=2u$ is a labelling in $\Z_M$ with distinct even values, and these lie in distinct slots, because a slot contains only one even residue. So the slots $\slot{2j}$ correspond to the elements $j$ of $\Z_N$, which we call \emph{positions} in this section.

By Lemma~\ref{lem:equations} a labelling is given by the label of the root and one element of $\Z_N$ for each axis. We call these $1+(N-4m)/2-1$ parameters the \emph{variables}; the first is the \emph{root variable}. We index an edge of the rooted tree by its lower end, the \emph{head}. An \emph{occurrence} of an axis is an edge along that axis, and it has a sign, that of the step away from the root.

\subsection{How axes repeat}\label{sec:repeat}
Let $v$ be a nonroot vertex. If $\opp v$ is not an ancestor of $v$, call the edge into $v$ a \emph{seed}. If $\opp v$ is an ancestor, then by Lemma~\ref{lem:roll}(2) the edge into $v$ has the axis and sign of the first edge on the path from $\opp v$ down to $v$. We say that it is a \emph{copy} of that edge. So an edge with head $v'$ and parent $u'$ can be copied only by the edge into $\opp{u'}$, and only if $\opp{u'}$ is a descendant of $v'$. Consequently copies form chains that run down the tree, each starting from a seed. The seeds of an axis are among the edges into $v$ and $\opp v$ for the pair that owns the axis at the root. So there are at most two. If there are two, then their heads are incomparable (neither is an ancestor of the other), and they have opposite signs.

\subsection{The conditions}
We assign the variables one at a time. At any moment the edges whose axes have been assigned form a forest. The component of the root has known labels, and in any other component the differences of labels are known. We always keep the labels within each component distinct. Suppose a new axis is assigned and joins two components. The difference of the labels of two newly connected vertices is a linear form in the new variable, whose coefficient is, by Lemma~\ref{lem:roll}(1), up to sign the number of occurrences of the axis on the path between them. If every axis occurs at most six times, a given pair of vertices therefore excludes at most six values of the variable.

\begin{definition}\label{def:orderly}
Let $\theta\in(0,1)$, $D_0=16/\theta$ and $D_1=D_0^{32}$. A sequence of rooted legal trees $T'$ on $N-4m$ cells is $\theta$-\emph{orderly} if every axis occurs at most six times and the variables can be ordered as follows, with constants $J,K_0$ that do not depend on $N$.
\begin{enumerate}
\item (Early variables.) First comes a list of variables beginning with the root variable. If $g_j$ is the number of vertices that join the component of the root at step $j$, with $g_0=1$, then
\begin{equation}\label{eq:early}
\sum_{j:\,g_j>0}D_1^{\,g_j}\le\frac N{1000}.
\end{equation}
During these steps all other components have $O(\log N)$ vertices.
\item (Batches.) The other variables form at most $J$ batches. When a batch is assigned, there is a subtree $S$ containing the root, all of whose edges have been assigned, such that every component of $T'-S$ has at most $K_0$ vertices and contains heads of edges of at most one variable of the batch. Every variable in a batch has at most two occurrences, and if there are two, their heads are incomparable and their signs opposite.
\item (Few repeated comparisons.) For a variable $t$ in a batch, the vertices that join the component of the root when it is assigned form its \emph{cluster}. There are at most $K_0$ of them. Their labels are $\sigma_vt+b_v$, where $\sigma_v=\pm1$ and $b_v$ is an integral linear form in earlier variables. For distinct $v,v'$ in this set call
\begin{equation}\label{eq:comparison}
b_{v'}-\sigma_{v'}\sigma_vb_v
\end{equation}
a \emph{comparison}. In every batch, each linear form occurs as a comparison $o(N)$ times.
\end{enumerate}
\end{definition}

To see where comparisons come from, suppose that $v$ is placed at the position $s=\sigma_vt+b_v$. Then $v'$ is placed at $\sigma_{v'}\sigma_vs$ plus the comparison. If one form occurred very often, then many variables would compete for the same pairs of positions.

\begin{proposition}\label{prop:outside}
Let $0<r<1$ and $\eps>0$, and let $0<\theta<\min(r,\eps)/10$. For every $\theta$-orderly sequence with $4m/N\to r$ and all large $N$ there is a labelling of $T'$ in $\Z_M$ with distinct even labels such that the set $H$ of unused slots satisfies $|H\triangle R|\le\eps N$ for a set $R$ that is regular of density $r$. The bounds depend only on $r$, $\eps$, the constants and error terms in Definition~\ref{def:orderly}, and the convergence of $4m/N$.
\end{proposition}

\subsection{Palettes}
Let $n_j$ be the number of vertices in the clusters of the $j$th batch, and $n_0=\sum g_j$ the number placed early. By adding empty batches we may assume that there are exactly $J\ge1$ of them. Give each position one of $J+3$ colours, independently, with probabilities
\begin{center}
\begin{tabular}{llll}
early & batch $j$ & fallback & free\\ \hline
$\theta$ & $n_j/N+\theta/J$ & $\theta$ & $\theta_*=4m/N+n_0/N-3\theta$
\end{tabular}
\end{center}
These add up to one because $N-4m=n_0+\sum n_j$. By \eqref{eq:early}, $n_0/N\le1/(1000D_1)<\theta$. So $0<\theta_*<r$ for large $N$. We realise the colouring by independent uniform reals in $[0,1]$, with the free colour first. Let $R$ be the set of slots $\slot{2j}$ such that the real of $j$ is less than $r$. Then $R$ contains all slots of free positions, and $R$ is regular of density $r$ with high probability by Lemma~\ref{lem:regular}.

The labelling will not use any free position. So if it succeeds, then $H$ and $R$ both contain the $\theta_*N+o(N)$ free slots, and
\[
|H\triangle R|\le4m+rN-2\theta_*N+o(N)=rN-4m-2n_0+6\theta N+o(N)\le(6\theta+o(1))N\le\eps N .
\]
We need two more properties of the colouring.

\begin{lemma}\label{lem:palettes}
With high probability the following hold.
\begin{enumerate}
\item Let $1\le l\le l_0=\lfloor\log N/(32\log D_0)\rfloor$, and let $a_iz+b_i$, $1\le i\le l$, be distinct expressions on $\Z_N$ with integers $1\le|a_i|\le6$ that remain distinct as pairs $(a_i,b_i)$. Then at least $\frac12N\theta^l$ elements $z$ give $l$ distinct early positions.
\item For every batch colour and for the fallback colour, with probability $\alpha$ say, and any at most $2K_0+2$ distinct expressions $\pm z+b_i$ on $\Z_N$, the proportion of $z$ for which all of them have this colour is $\alpha^l+o(1)$, where $l$ is their number.
\end{enumerate}
\end{lemma}
\begin{proof}
Two of the expressions in (1) agree for at most $12$ values of $z$, so the expected number of good $z$ is at least $(N-O(l^2))\theta^l$. One position affects at most $6l$ values of $z$. By \eqref{eq:mcd} the failure probability is at most $\exp(-\Omega(N\theta^{2l}/l^2))\le\exp(-N^{7/8})$ for large $N$, since $\theta^{l_0}\ge D_0^{-l_0}\ge N^{-1/32}$. There are only $\exp(O(\log^2N))$ lists. Part (2) is proved like Lemma~\ref{lem:regular}.
\end{proof}
Fix a colouring with all these properties.

\subsection{The early variables}
At step $j$ let the new variable be uniformly random among the values that place the $g_j$ new vertices at distinct unused early positions and keep the labels in every other component distinct. If there are fewer than $ND_0^{-g_j}$ such values (when $g_j>0$) or fewer than $N/2$ (when $g_j=0$), stop.

\begin{lemma}\label{lem:early}
With high probability the procedure does not stop. Moreover, for any nonzero integral linear form in the early variables with coefficients at most $24$ in absolute value, the probability that it takes a given value in $\Z_N$ is $o(1)$, uniformly, also conditionally on not stopping.
\end{lemma}
\begin{proof}
The labels of the $g_j$ new vertices are expressions $a_iz+b_i$ in the new variable $z$ with $1\le|a_i|\le6$. Two with the same slope have different $b_i$: the path between the two vertices has total coefficient zero on the new axis, so by Lemma~\ref{lem:roll}(1) it does not use this axis, so the two vertices were already in one component and had distinct labels relative to it. By \eqref{eq:early}, $D_1^{g_j}\le N$, that is, $g_j\le l_0$. So Lemma~\ref{lem:palettes}(1) applies to these lists. The condition on the other components excludes $O(\log^2N)$ values, since each new component contains one of at most six new edges and has $O(\log N)$ vertices.

As long as the procedure has not stopped, a given position is used at step $j$ with conditional probability at most $\varrho_j=6g_jD_0^{g_j}/N$. By \eqref{eq:early} and $gD_0^g\le D_1^g$ we have $\sum_j\varrho_j\le6/1000$. Fix a list as in Lemma~\ref{lem:palettes}(1) of length $l$. Let $Z_j$ be the number of $z$ that give $l$ distinct early positions, none of which is used in the steps up to $j$; after stopping, no more positions are used. Then $\E(Z_j\mid\text{past})\ge(1-l\varrho_j)Z_{j-1}$. Put $\beta_j=\prod_{h\le j}(1-l\varrho_h)$. Since $l\varrho_h=o(1)$, we have $\beta_j\ge\exp(-2l\sum\varrho_h)\ge e^{-l/4}$. The process $Z_j/\beta_j$ is a submartingale, and the differences between its values and their conditional means are at most $6lg_j/\beta_j=O(N^{1/32}\log^2N)$. By \eqref{eq:mcd} for martingales, the sum of these differences is below $-\frac14N\theta^l$ at some step with probability at most $\exp(-N^{1/2})$ for large $N$. So with high probability, for all lists and all steps,
\[
Z_j\ge\tfrac14N\theta^le^{-l/4}\ge2ND_0^{-l}.
\]
The last inequality holds because $(16e^{-1/4})^l\ge8$. For the list of the next step, with $l=g_j$, this leaves more than $ND_0^{-g_j}\ge N^{31/32}$ values after the exclusions for the other components. So the procedure does not stop.

For the second statement, consider the last variable with a nonzero coefficient. Given the earlier ones, at most $24$ of its values give the prescribed value of the form, and each has conditional probability at most $\max(N^{-31/32},2/N)$. Conditioning on an event of probability $1-o(1)$ changes this by a factor $1+o(1)$.
\end{proof}

\subsection{The batches}
Consider a batch with colour probability $\alpha\ge\theta/J$, and suppose that the earlier variables have been assigned, such that the labels within each component are distinct, no position of the colour of the batch has been used, and at most $\delta_NN$ fallback positions have been used. Suppose also that each element of $\Z_N$ occurs at most $\delta_NN$ times as the value of a comparison \eqref{eq:comparison} of this batch, where $\delta_N\to0$ is a given sequence.

\begin{lemma}\label{lem:batch}
Under these assumptions the variables of the batch can be assigned at random such that the vertices in their clusters are placed at distinct positions of the colour of the batch, except for $o(N)$ vertices, which are placed at unused fallback positions; such that all components keep distinct labels; and such that for each $l\le4$, any $l$ distinct variables of the batch take given values with probability at most $N^{-l+o(1)}$. The error terms depend only on $\delta_N$ and the constants.
\end{lemma}
\begin{proof}
Each component of $T'-S$ meets only one variable of the batch, so the effects of different variables are separate. A variable $t$ changes only boundedly many components other than that of the root, all of bounded size, and by the discussion before Definition~\ref{def:orderly} it has to avoid $O(1)$ values for their sake. We call the other values \emph{permitted} for a colour if they place the cluster of $t$ at distinct positions of that colour. If this cluster has $k\ge1$ vertices, then their labels are $k$ distinct expressions $\sigma_vt+b_v$. Indeed two vertices with the same sign $\sigma_v$ lie below the same occurrence of $t$, because two occurrences have opposite signs. So they were in one component before. Hence there are $N(\alpha^k+o(1))$ permitted values for the colour of the batch, by Lemma~\ref{lem:palettes}(2), and $N(\theta^k+o(1))$ for the fallback colour.

Let $I$ be the set of variables with nonempty clusters. Consider the hypergraph whose vertices are $I$ and the positions of the colour of the batch, with an edge for each $t\in I$ and each permitted value, consisting of $t$ and the positions taken. Give the edges at $t$ equal weights with sum one. These weights are $O(1/N)$. The total weight through a variable and a position is $O(1/N)$. Through two positions $s,s'$ it is $o(1)$: if $v,v'$ are placed at $s,s'$ then $s'$ equals $\sigma_{v'}\sigma_vs$ plus the comparison of $v,v'$, so the comparison takes one of the two values $s'\mp s$, which happens for $o(N)$ pairs $v,v'$.

The loads at positions may exceed one, but only slightly in total. Suppose a vertex $v$ in a cluster of $k$ vertices is placed at $s$. The other vertices $v'$ are at $\sigma_{v'}\sigma_vs$ plus the comparison of $v,v'$. Let $\Pi_v(s)$ be $1$ if all these $k-1$ positions have the colour of the batch, and $0$ otherwise. The load at $s$ is at most
\[
\sum_v\frac{\Pi_v(s)}{N(\alpha^{k(v)}+o(1))},
\]
where $k(v)$ is the size of the cluster containing $v$. The mean of $\Pi_v$ over $s\in\Z_N$ is $\alpha^{k(v)-1}+o(1)$. We claim that for each $k$,
\begin{equation}\label{eq:loads}
\frac1N\sum_s\Bigl|\frac1N\sum_{v:k(v)=k}\bigl(\Pi_v(s)-\alpha^{k-1}\bigr)\Bigr|=o(1).
\end{equation}
By the Cauchy--Schwarz inequality it suffices to bound the mean square. A pair $v_1,v_2$ whose lists of expressions in $s$ have no common member contributes $o(1)$ by Lemma~\ref{lem:palettes}(2), and the other pairs number $o(N^2)$, because each comparison value occurs $o(N)$ times. This proves \eqref{eq:loads}. Replacing $\Pi_v$ by its mean gives the load $\sum_v\alpha^{k(v)-1}/(N\alpha^{k(v)})=n_j/(N\alpha)\le1$. So the total excess of the loads over one is $o(N)$, and we remove it by reducing weights at the overloaded positions, which costs $o(N)$ in total weight.

By Corollary~\ref{cor:round} there is a random matching that misses only $o(N)$ variables of $I$, in which $l$ given variables take given values with probability at most $N^{-l+o(1)}$. Assign to the missed variables one after another a uniformly random permitted value for the fallback colour that uses only unused fallback positions. Including those used before this batch, only $o(N)$ fallback positions are ever used, and each excludes at most $K_0$ values, one for each vertex of the cluster. So a positive proportion of all values is available at every step. To a variable with an empty cluster assign a uniformly random value among the $N-O(1)$ allowed ones. The last statement of the lemma follows by considering which of the $l$ variables are covered by the matching: for these use the bound for the matching, and for the others, given the matching, multiply the successive conditional probabilities $O(1/N)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:outside}]
Assign the early variables, conditioned on success. They use only early positions. Each batch uses only positions of its own colour and $o(N)$ fallback positions, and there are $J$ batches. So the assumptions of Lemma~\ref{lem:batch} on used positions and on components hold before each batch. We claim by induction that the assumption on comparisons also holds with high probability, for a suitable $\delta_N\to0$. We then condition on it and apply the lemma.

Take two comparisons of the batch that are different as linear forms. Their difference is a nonzero integral form in earlier variables. Its coefficients are at most $24$ in absolute value, since it involves the labels of four vertices and each label has coefficients at most six. Look at the last stage, either the early stage or one of the earlier batches, that contains a variable with a nonzero coefficient. If it is the early stage, the difference vanishes in $\Z_N$ with probability $o(1)$ by Lemma~\ref{lem:early}. If it is a batch, then at most four variables of this batch occur in the form, because the path from the root to a vertex meets at most one component of $T'-S$ and hence uses at most one variable of the batch. Let $l\in\{1,\dots,4\}$ be their number. Given all earlier stages, at most $24N^{l-1}$ combinations of values of these $l$ variables make the form vanish, and each has probability at most $N^{-l+o(1)}$ by Lemma~\ref{lem:batch}. So again the difference vanishes with probability $o(1)$. We have conditioned on boundedly many events of probability $1-o(1)$ on the way, which does not affect this conclusion.

The batch has $O(N)$ comparisons. By Definition~\ref{def:orderly}(3) only $o(N^2)$ ordered pairs of them are equal as linear forms. So the expected number of ordered pairs with equal values is $o(N^2)$. This number is at least the square of the largest multiplicity of a value. By Markov's inequality the largest multiplicity is at most $\delta_NN$ with high probability, for some $\delta_N\to0$. This completes the induction.

After the last batch all axes are assigned and $T'$ is one component with distinct labels, none of them in a free position. The estimate for $|H\triangle R|$ was given above.
\end{proof}

\section{Almost every tree is orderly}\label{sec:trees}

We return to the random pair $(T,\mu)$, with $T$ rooted at the vertex $1$, and to the $m$ groups of Lemma~\ref{lem:supply}, so that $r=2\cdot10^{-6}$. Let $T'$ be the tree of the cells outside the groups.

\begin{proposition}\label{prop:orderly}
For every $\theta\in(0,1)$ and $\delta>0$ there are constants $J,K_0$ and error terms such that, for all large $N$, the probability given legality that the groups exist and $T'$ satisfies the conditions of Definition~\ref{def:orderly} with these data is at least $1-\delta$. Moreover, whether it does so is determined by the data on which we condition in Lemma~\ref{lem:supply}.
\end{proposition}

Let $K\ge5$ be a constant. The \emph{skeleton} $S$ is the set of vertices that have at least $K$ descendants, counting the vertex itself. It is a subtree containing the root for $N\ge K$, and every component of $T-S$ has fewer than $K$ vertices. We call a vertex $v$ \emph{flagged} if $\opp v\in S$ or $\opp v$ is an ancestor of $v$. Flagged vertices are the source of all trouble: if the head of an edge is not flagged, then the edge is a seed, and the other seed of its axis, if there is one, has its head outside $S$. We show that they are rare and do not cluster.

\subsection{Estimates}
\begin{lemma}\label{lem:treefacts}
With high probability the maximum degree of $T$ is at most $1+\lceil\log N\rceil$ and the height is at most $N^{3/5}$. The expected number of $k$-element vertex sets that induce a connected subgraph of $T$ is at most $Ne^k$. Finally $\E|S|=O(N/\sqrt K+\sqrt N)$.
\end{lemma}
\begin{proof}
A vertex has degree one plus the number of its occurrences in the Pr\"ufer word, a uniform word of length $N-2$. So it has degree above $h$ with probability at most $\binom{N-2}hN^{-h}\le1/h!$. By \eqref{eq:forest} the expected number of ordered paths with $h$ edges is $(N)_{h+1}(h+1)/N^h\le N(h+1)e^{-h(h+1)/2N}$, which tends to $0$ for $h=\lfloor N^{3/5}\rfloor$. For $k\ge2$ the expected number of connected $k$-sets is at most $\binom Nkk^{k-2}\cdot k/N^{k-1}\le Nk^{k-1}/k!\le Ne^k$.

For $1\le h<N$ the expected number of vertices with exactly $h$ descendants is
\[
\binom{N-1}hh^{h-1}(N-h)^{N-h-1}/N^{N-2}=O\Bigl(\frac{N^{3/2}}{h^{3/2}(N-h)^{1/2}}\Bigr),
\]
by choosing the descendants, the tree on them, the tree on the other vertices and the parent, and by Stirling's formula. Sum over $h\ge K$, separately for $h\le N/2$ and $h>N/2$, and add the root.
\end{proof}

\begin{lemma}\label{lem:six}
With high probability, also given legality, every axis occurs at most six times.
\end{lemma}
\begin{proof}
Suppose a chain contains three copies in succession, with heads $v_0,v_1,v_2,v_3$ from the top. By Section~\ref{sec:repeat}, $v_{i+1}$ is matched to the parent of $v_i$ and is a descendant of $v_i$, for $i=0,1,2$. If the height is at most $N^{3/5}$ there are at most $N\cdot(N^{3/5})^3$ such sequences, as one sees by starting with $v_3$. The three matched pairs are distinct, so each sequence has the required matching with probability at most $1/((N-1)(N-3)(N-5))$. The sum is $O(N^{-1/5})$, and conditioning on legality costs a factor of at most $4$. So with high probability every chain has at most three edges, and an axis has at most two chains.
\end{proof}

\begin{lemma}\label{lem:flags}
Let $0<\rho<1/10$. Let $Z_k$ be the number of connected $k$-element vertex sets of which at least half are flagged, if $|S|\le\rho N$ and the height is at most $N^{3/5}$, and $Z_k=0$ otherwise. Let $k_*=\lceil10\log N\rceil$. For large $N$ and $1\le k\le k_*$,
\[
\E Z_k\le N(2e\sqrt{3\rho})^k .
\]
\end{lemma}
\begin{proof}
The tree and the matching are independent, and $S$, the height and the connected sets depend only on the tree. Given the tree, a connected set and a subset $U$ of $h=\lceil k/2\rceil$ of its vertices, we bound the probability that all of $U$ is flagged. If $j$ matched pairs lie inside $U$, there are at most $h^{2j}$ ways to choose them, and each choice has probability at most $(2/N)^j$. Now expose the partners of the other $h-2j$ vertices of $U$ in turn. Each has to be in $S$ or to be an ancestor, which has conditional probability at most $(\rho N+N^{3/5})/(N-2k-1)\le2\rho$. So the probability is at most
\[
\sum_{j\ge0}(2\rho)^{h-2j}h^{2j}(2/N)^j\le(2\rho)^h\sum_{j\ge0}\Bigl(\frac{h^2}{2\rho^2N}\Bigr)^j\le(3\rho)^h
\]
for large $N$. There are at most $2^k$ subsets $U$. Now use Lemma~\ref{lem:treefacts}.
\end{proof}

\begin{corollary}\label{cor:structure}
Let $D_1>1$ and $\delta>0$. There are constants $\rho>0$ and $K$ such that for large $N$, with probability at least $1-\delta/2$ given legality,
\begin{gather}
|S|\le\rho N,\qquad\rho D_1^6\le\tfrac1{2000},\qquad\sum_{k=1}^{k_*}D_1^{6k}Z_k\le\tfrac N{4000},\label{eq:struct1}\\
Z_k=0\quad\text{for }\lfloor k_*/3\rfloor\le k\le k_*,\label{eq:struct2}
\end{gather}
the conclusions of Lemma~\ref{lem:six} and the first sentence of Lemma~\ref{lem:treefacts} hold, and at most $\log N$ edges with head outside $S$ have a copy.
\end{corollary}
\begin{proof}
First choose $\rho$ small enough in terms of $D_1$ and $\delta$. By Lemma~\ref{lem:flags} the expectation of the sum in \eqref{eq:struct1}, divided by $N$, is bounded by a geometric series whose sum tends to $0$ with $\rho$. The expectation of $\sum Z_k$ over the range in \eqref{eq:struct2} is $o(1)$ for small $\rho$, because $k\ge3\log N$. Then choose $K$ so large that $|S|\le\rho N$ holds with sufficiently large probability, by Lemma~\ref{lem:treefacts}. If an edge with head $v\notin S$ has a copy, then the parent of $v$ is matched to one of the fewer than $K$ descendants of $v$. This has probability at most $K/(N-1)$ given the tree. So the expected number of such edges is at most $2K$. In all cases use Markov's inequality, and recall that conditioning on legality costs a factor of at most $4$.
\end{proof}

\subsection{The order}
Fix $\theta$ and let $D_0,D_1$ be as in Definition~\ref{def:orderly}. Suppose that the conclusions of Corollary~\ref{cor:structure} and Lemma~\ref{lem:supply} hold. The cells of the groups are outside $S$, since a cell of a group has at most two descendants. We keep the definitions of $S$ and of flags from the full tree $T$. No path between cells of $T'$ enters a group, and no cell of $T'$ is matched into a group. So seeds, copies and flags in $T'$ are the same as in $T$. The partner of a cell of a group lies in the same group, so it is outside $S$, and it is not an ancestor. So the cells of the groups are not flagged, whatever the hidden bijection is. Hence everything below depends only on the data in Lemma~\ref{lem:supply}, which proves the last statement of Proposition~\ref{prop:orderly}.

\emph{First part of the early list.} After the root variable, go through the edges of $S$ from the root outwards, parents before children, and assign the axis of an edge when it is reached, unless this has been done before. We call this edge the \emph{trigger}, and its head the \emph{trigger vertex} of the step.

A trigger is a seed, since the edge that it would copy lies above it in $S$ and has been treated before. All other occurrences of the same axis have flagged heads: a copy has its partner as an ancestor, and the head of the other seed is the partner of the trigger vertex, which is in $S$. When a trigger is assigned, all edges above it have been assigned. So from this moment on its head is in the component of the root. It follows that in any component other than that of the root all vertices are flagged, except possibly the top one. If such a component had $k_*$ or more vertices, it would contain a connected set of $k_*$ vertices of which at least half are flagged, contradicting \eqref{eq:struct2}. So these components have fewer than $k_*=O(\log N)$ vertices.

Now consider the vertices that join the component of the root at some step. They form at most six connected pieces, each attached by a new edge. All of them are flagged except possibly the trigger vertex, because earlier trigger vertices are already in the component of the root. Let $g$ be their number. If $g\le6$, then $D_1^g\le D_1^6$, and there are at most $|S|$ steps, so by \eqref{eq:struct1} such steps contribute at most $N/2000$ to \eqref{eq:early}. If $g>6$, the largest piece has $h\ge\max(2,g/6)$ vertices, at least half of which are flagged, and $h<k_*$ as before. So $D_1^g\le D_1^{6h}$, and the piece is one of the sets counted by $Z_h$. The pieces for different steps are disjoint. So these steps contribute at most $N/4000$.

\emph{Second part of the early list.} Next assign all remaining axes on which some edge has a copy. All their edges have heads outside $S$, so there are at most $\log N$ of them. Since $S$ now lies in the component of the root, every step adds at most $6K$ vertices to it, and all other components have fewer than $K$ vertices. The contribution to \eqref{eq:early} is at most $D_1^{6K}\log N=o(N)$. The contribution of the root variable is $D_1$. Altogether \eqref{eq:early} holds for large $N$.

\emph{The batches.} Each remaining axis has only seeds, hence at most two occurrences, and if there are two, their heads are incomparable and the signs opposite. Call two such axes adjacent if some component of $T'-S$ contains heads of both. An axis has at most $2K$ neighbours, since its at most two heads lie in at most two components. So the axes can be coloured with $J=2K+1$ colours such that adjacent axes have different colours, and we take the colour classes as batches. The components of $T'-S$ have fewer than $K$ vertices, so condition (2) of Definition~\ref{def:orderly} holds with $K_0=2K$, which also bounds the sizes of the clusters.

\subsection{Repeated comparisons}
It remains to verify condition (3). Let $v,v'$ belong to the cluster of a variable $t$. Let $c_v$ be the vector of all coefficients of the label of $v$, for all axes and the root variable. If $\sigma_v=\sigma_{v'}$, the comparison \eqref{eq:comparison} has coefficient vector $c_{v'}-c_v$, and otherwise $c_{v'}+c_v$, because the coefficients of $t$ cancel. The coefficient of the root variable is $0$ or $2$ respectively, so the two kinds cannot be equal.

\emph{Equal signs.} Then $v$ and $v'$ lie below the same occurrence of $t$, and the path between them lies in a component of $T'-S$, of size less than $K$. The vector $c_{v'}-c_v$ is nonzero at some axis on this path, by Lemma~\ref{lem:roll}(1). This axis has at most six occurrences. So at most $6K^2$ ordered pairs have a given difference vector.

\emph{Opposite signs.} We compare $c_v$ with a path in a contracted skeleton. Call an edge of $S$ \emph{repeated} if its axis occurs at least twice in $S$. We claim that the head $v$ of a repeated edge, or its parent, is flagged. If the edge is a copy, then $\opp v$ is an ancestor of $v$. If it is a seed and the other seed of its axis is also in $S$, then $\opp v\in S$. If it is a seed and the other seed is not in $S$, then no copy in the chain of the other seed is in $S$ either, so there is a copy in $S$ in the chain of $v$. Then the first copy in this chain is also in $S$, and its head is the partner of the parent of $v$.

Contract all repeated edges in $S$ and let $T_0$ be the resulting tree. Let $h=\lfloor k_*/3\rfloor$. We claim that fewer than $h$ vertices are flagged in the subtree $Q\subset S$ that is contracted to a given vertex of $T_0$. Otherwise order the flagged vertices of $Q$ so that ancestors come first, take the first $h$ of them, and add the paths from them to the top vertex of $Q$. An unflagged vertex added in this way has a child on one of these paths. The edge to this child is repeated, so the child is flagged, and it is among the first $h$ because it is an ancestor of one of them or equal to it. Different unflagged vertices have different children. So we have a connected set of between $h$ and $2h\le k_*$ vertices, at least half of them flagged, in contradiction to \eqref{eq:struct2}. This proves the claim. Every unflagged vertex of $Q$ is adjacent to a flagged one, unless $Q$ is a single vertex. Since degrees are $O(\log N)$, we get $|Q|=O(\log^2N)$, and $T_0$ has maximum degree $O(\log^3N)$.

Now consider only the coordinates of $c_v$ that belong to axes occurring exactly once in $S$, with signs chosen so that these occurrences are positive. For $v\in S$ this vector is the indicator vector of the set of edges on the path from the root to the image of $v$ in $T_0$. For a general cell $v$ of $T'$ let $s(v)$ be the image in $T_0$ of its last ancestor in $S$. Then the vector differs from the indicator vector of the path to $s(v)$ by at most $K$ in $\ell^1$ norm.

Suppose that two pairs $v_1,v_1'$ and $v_2,v_2'$ with opposite signs give the same comparison. Then the sums of the indicator vectors for $s(v_1),s(v_1')$ and for $s(v_2),s(v_2')$ differ by at most $4K$ in $\ell^1$ norm. For two pairs of vertices of a rooted tree, the $\ell^1$ distance between these sums of path indicators equals the least total distance in a matching of the first pair to the second. To see this, note that across each edge one must carry at least the difference between the numbers of members of the two pairs below it, and moving unmatched members upwards from the leaves, and matching whenever possible, achieves this. So $s(v_2)$ and $s(v_2')$ are both within distance $4K$ of $\{s(v_1),s(v_1')\}$. A ball of radius $4K$ in $T_0$ has $(\log N)^{O(K)}$ vertices, and each vertex of $T_0$ is $s(v)$ for at most $O_K(\log^3N)$ cells $v$. So each form occurs at most $(\log N)^{O(K)}=o(N)$ times. This proves condition (3) and completes the proof of Proposition~\ref{prop:orderly}.\qed

\subsection{Proof of Theorem~\ref{thm:label}}
Let $r=2\cdot10^{-6}$, so that $4m/N\to r$ in Lemma~\ref{lem:supply}. Take $\eps$ from Theorem~\ref{thm:ext} and $\theta<\min(r,\eps)/10$. Let $\delta>0$. By Proposition~\ref{prop:orderly}, with probability at least $1-\delta$ given legality the groups exist and $T'$ satisfies the conditions of Definition~\ref{def:orderly} with fixed constants and error terms. Whether this happens is determined before the hidden bijection is revealed. When it does, Proposition~\ref{prop:outside} gives a labelling of the outside cells that satisfies the hypotheses of Theorem~\ref{thm:ext}. Choose one that depends only on the data revealed so far. By Lemma~\ref{lem:supply} the hidden bijection is uniformly random given these data. So by Theorem~\ref{thm:ext} the labelling extends with probability $1-o(1)$, uniformly. The probability of failure is at most $\delta+o(1)$, and $\delta$ was arbitrary. The existence of a labelling does not depend on the names of the facets, so the statement about the random pair $(T,\mu)$ is the statement about spanning trees of the facet graph.\qed

Theorem~\ref{thm:main} follows by Lemma~\ref{lem:tiling}.

\section{Counting each shape once}\label{sec:sym}

A random labelled tree could tile with high probability while a random shape does not, if the shapes that do not tile had unusually many symmetries. We rule this out.

\subsection{Shapes and automorphisms}
Call two legal pairs $(T,\mu)$ \emph{isomorphic} if a permutation of $\{1,\dots,N\}$ carries one to the other. A symmetry of the cube is the same as a permutation of the facets that preserves opposite pairs. So isomorphism classes of legal pairs correspond to unfoldings up to symmetries of the cube. They also correspond to polycubes up to isometry. Indeed the tree can be recovered from the polycube, since two cells share a $(d-2)$-face exactly when they are adjacent in $T$ (Section~\ref{sec:labels}), and rolling along the tree recovers which facets are opposite. An isometry between two such polycubes preserves the set of directions of their boundary faces, which contains all coordinate directions. So it is a signed permutation of the coordinates followed by a translation, and the translation is integral.

Let $\zeta(T,\mu)$ be the number of automorphisms of a legal pair. By \eqref{eq:legal} there are $(N-1)!!\,B_N$ legal pairs, where $B_N=N^{N-2}(1-2/N)^{N/2}$. An isomorphism class contains $N!/\zeta$ pairs. Since $N!=2^d\,d!\,(N-1)!!$, the number of classes is
\begin{equation}\label{eq:classes}
\frac{B_N}{2^d\,d!}\ \E(\zeta\mid\text{legal}),
\end{equation}
and for a property $\mathcal B$ of isomorphism classes the proportion of classes with property $\mathcal B$ is $\E(\zeta\1_{\mathcal B}\mid\text{legal})/\E(\zeta\mid\text{legal})$.

\subsection{Automorphisms that move many points}
\begin{lemma}\label{lem:auto}
The expected number of automorphisms of $(T,\mu)$ that move at least $h$ points is $O(2^{-h})+O(N^22^{-N})$, uniformly in $h\ge0$, with or without conditioning on legality.
\end{lemma}
\begin{proof}
It is enough to treat the unconditioned model. Consider a permutation $\gamma$ with $m_l$ cycles of length $l$ for $l\ge2$, with $k=\sum lm_l$ moved points, $f=N-k$ fixed points, and $c=\sum m_l$. We put $(-1)!!=1$. If $\gamma$ preserves $\mu$, the partner of a fixed point is fixed, so $f$ is even.

\emph{The tree.} Let $f\ge2$ and suppose $\gamma$ preserves $T$. The path between two fixed points is fixed pointwise, so the fixed points induce a tree. Root $T$ at a fixed point. Then $T$ is determined by the tree on the fixed points and the parents of one representative of each cycle. So there are at most $f^{f-2}N^c$ such trees, and $\gamma$ preserves $T$ with probability at most $N^{c-k}$. If $f=0$, remove all leaves repeatedly until a vertex or an edge is left. It is invariant, so it is an edge whose ends are exchanged. There are at most $N$ choices for it among the $2$-cycles, and then at most $N^{c-1}$ choices of parents, so the probability is at most $N^2N^{c-k}$.

\emph{The matching.} If $\gamma$ preserves $\mu$, then $\mu$ pairs each cycle with another cycle of the same length $l$, in one of $l$ ways, or pairs each point of a cycle of even length with the opposite point. So $\gamma$ preserves $\mu$ with probability at most
\[
\frac{(f-1)!!}{(N-1)!!}\prod_{l\ge2}\sum_{j\le m_l/2}\frac{m_l!\,l^j}{(m_l-2j)!\,2^jj!}.
\]
The first factor is at most $(2e/N)^{k/2}$. Indeed its inverse is the product of the $k/2$ largest odd numbers below $N$, whose geometric mean is at least that of all odd numbers below $N$, and $(N-1)!!\ge(N/2)!\ge(N/2e)^{N/2}$.

There are at most $N^k/\prod_ll^{m_l}m_l!$ permutations of this cycle type. Multiplying, the expected number of automorphisms of this type is, for $f\ge2$, at most
\[
(2e)^{k/2}\prod_{l\ge2}N^{-(l/2-1)m_l}\sum_{j\le m_l/2}\frac1{l^{m_l-j}(m_l-2j)!\,2^jj!},
\]
and at most $N^2$ times this for $f=0$. Multiply the displayed bound by $2^k$ and sum over all types. Writing $m_l=i+2j$, we get at most
\[
\prod_{l=2}^N\exp\Bigl(\frac{z_l}l+\frac{z_l^2}{2l}\Bigr),\qquad z_l=(2\sqrt{2e})^lN^{1-l/2}.
\]
Here $z_2=8e$, and $\sum_{l\ge3}(z_l+z_l^2)=O(N^{-1/2})$. So the product is bounded. Hence the types with $f\ge2$ and $k\ge h$ contribute $O(2^{-h})$, and those with $f=0$, for which $k=N$, contribute $O(N^22^{-N})$.
\end{proof}

\begin{lemma}\label{lem:nobias}
Let $\mathcal B$ be a property of isomorphism classes with $\P(\mathcal B\mid\text{legal})\to0$. Then $\E(\zeta\1_{\mathcal B}\mid\text{legal})\to0$.
\end{lemma}
\begin{proof}
Fix $h$ and let $\zeta_h$ be the number of automorphisms of $(T,\mu)$ that move at least $h$ points. If some automorphism $\gamma$ moves at least $2h$ points, then multiplication by $\gamma$ maps the automorphisms that move fewer than $h$ points injectively to automorphisms that move at least $h$, so $\zeta\le2\zeta_h$. Otherwise every automorphism moves fewer than $2h$ points. Let $U$ be the set of all points moved by some automorphism. A uniformly random automorphism moves a given point of $U$ with probability at least $\frac12$, because the stabiliser of the point is a proper subgroup. So $|U|/2\le2h$, and $\zeta\le(4h)!$. In both cases $\zeta\le2\zeta_h+(4h)!$. Hence
\[
\E(\zeta\1_{\mathcal B}\mid\text{legal})\le2\,\E(\zeta_h\mid\text{legal})+(4h)!\,\P(\mathcal B\mid\text{legal}),
\]
and the limit superior of the right side is $O(2^{-h})$ by Lemma~\ref{lem:auto}. Let $h\to\infty$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nets}}
Having a labelling as in Theorem~\ref{thm:label} is a property of isomorphism classes. Since $\zeta\ge1$, the first statement follows from Theorem~\ref{thm:label}, Lemma~\ref{lem:nobias} and the formula for proportions after \eqref{eq:classes}.

For the number of classes we compute the limit of $\E(\zeta\mid\text{legal})$. By Lemma~\ref{lem:auto} we may take the limit separately for each number $k$ of moved points and sum. By the bound in the proof of that lemma, types with a cycle of length at least three contribute $o(1)$ for fixed $k$. So let $k=2a$ and consider permutations $\gamma$ that consist of $a$ transpositions. Let $f=N-2a$. In a tree preserved by $\gamma$, consider the parents of the $a$ representatives. If all of them are fixed points, the moved points are leaves that hang in pairs from fixed points, and there are $f^{f-2}f^a$ such trees. The trees for which some parent is a moved point are fewer by a factor $O_a(1/N)$ and contribute $o(1)$. The moved points can be matched among themselves in $\sum_j\frac{a!}{(a-2j)!\,j!}$ ways that $\gamma$ preserves; moved points that are leaves are never adjacent to each other, so legality only concerns the fixed points, for which there are $(f-1)!!\,B_f$ legal pairs. The number of these $\gamma$ is $(N)_{2a}/(2^aa!)$. So the contribution of $k=2a$ tends to
\[
\lim_{N\to\infty}\frac{(N)_{2a}}{2^aa!}\cdot\frac{f^a(f-1)!!\,B_f}{(N-1)!!\,B_N}\sum_{j\le a/2}\frac{a!}{(a-2j)!\,j!}
=\Bigl(\frac{e^{-2}}2\Bigr)^a\sum_{j\le a/2}\frac1{(a-2j)!\,j!},
\]
since $f^{f-2}/N^{N-2}\sim e^{-2a}N^{-2a}$ and $(f-1)!!/(N-1)!!\sim N^{-a}$, and the factors $(1-2/f)^{f/2}$ and $(1-2/N)^{N/2}$ have the same limit. Summing over $a=i+2j$ with $y=e^{-2}/2$ gives $\exp(y+y^2)=\exp(\frac12e^{-2}+\frac14e^{-4})$. Together with \eqref{eq:classes} and $B_N\sim e^{-1}N^{N-2}$ this proves \eqref{eq:count}.\qed

As a check, Table~\ref{tab:count} compares \eqref{eq:count} with the exact numbers, which are listed up to $d=100$ in \cite{OEIS91159}.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccc}
\toprule
$d$ & 4 & 6 & 10 & 20 & 50 & 100\\ \midrule
exact number $/$ formula \eqref{eq:count} & 0.9668 & 0.9450 & 0.9658 & 0.9829 & 0.9932 & 0.9966\\
\bottomrule
\end{tabular}
\caption{The number of distinct unfoldings compared with \eqref{eq:count}.}
\label{tab:count}
\end{table}

\section{The formal proof}\label{sec:lean}

Theorems~\ref{thm:main}, \ref{thm:nets} and~\ref{thm:label} have been proved in Lean~4 with the library Mathlib. The proof is complete, and it uses only the three standard axioms of Lean (propositional extensionality, choice, and the soundness of quotients). The Lean files and the programs behind the computations are at
\begin{center}\url{https://github.com/jvvk/mathematics/tree/main/cube-unfoldings-almost-all}\end{center}

\subsection*{What the formal statements say}
A facet of the $d$-cube is a coordinate with a sign, and an unfolding is a tree on the $2d$ facets that never joins opposite ones. The rolling rule of Section~\ref{sec:labels} is a definition. The theorems hold for every way of rolling the cube along the tree, and a separate theorem states that there is one. The polycube is the union of the closed unit cubes at the resulting positions. A tiling is a family of translates of $P$ and $-P$ that covers $\R^{d-1}$ and whose members have disjoint interiors. In Theorem~\ref{thm:nets} a shape is an orbit of trees under the symmetries of the cube. The remark in Section~\ref{sec:sym} that these orbits correspond to polycubes up to isometry is not part of the formal proof. Neither are the computations for $d\le4$ and Table~\ref{tab:count}.

\subsection*{Where the formal proof differs}
It has the same plan as the proof given here, and replaces several random arguments by deterministic ones that are easier to check in detail.
\begin{itemize}
\item \emph{Rounding.} Fractional matchings are rounded by following a potential function, as in Dumas's formal proof \cite{Dumas}. Where we use that given edges are chosen together with small probability, the formal proof adds to the potential the expected number of coincidences.
\item \emph{The reserve.} With a suitable choice of the label of $x$ in the central group, each end of a seat needs one switch instead of a connection of two. The graph of Lemma~\ref{lem:robust} is only required to have few edges.
\item \emph{The outside cells.} Each early variable is given a value that creates as few new coincidences among comparisons as the average value does, so no martingale is needed. It is then enough that the equal pairs of comparisons are a small constant proportion of all pairs. Accordingly the contracted tree in Section~\ref{sec:trees} is replaced by first moment bounds.
\item \emph{The groups.} All three parts of a group are cut from pendant paths with three vertices. This gives the smaller density $r=10^{-9}$.
\item \emph{Symmetries.} The matching of opposite facets is kept fixed. The sum of the numbers of automorphisms over all trees is then the sum, over the symmetries of the cube, of the numbers of trees they preserve, and the limit is taken in this second sum.
\end{itemize}

\section{Concluding remarks}

\subsection*{Every unfolding}
Theorem~\ref{thm:label} suggests asking whether every unfolding has a labelling with one label in each slot modulo $4d$. By Lemma~\ref{lem:tiling} this would answer O'Rourke's question. For $d\le4$ we checked by computer that every unfolding has one.

The proof uses groups of four cells that can be relabelled without disturbing the others. Not every tree offers such freedom. A group has three leaves, so a path contains none. Paths tile by Firet's theorem, for a different reason, but a proof for every tree will need another idea or a combination of the two.

\subsection*{Effective versions}
We have not tried to find a dimension from which, say, half of all unfoldings tile. The constants above, beginning with the density $r=2\cdot10^{-6}$ of the groups, make any such bound very large. The computations for $d\le6$ suggest that there may be no exceptions at all.

\section*{Acknowledgements and use of AI tools}
The question is due to Joseph O'Rourke, and the use of a linear form modulo $4d$ for tilings by $P$ and $-P$ to Jelmer Firet.

The proof of Theorems~\ref{thm:main}, \ref{thm:nets} and \ref{thm:label} was found by GPT-6.3 Astra (OpenAI), run through Codex. Claude Fable~5.2 (Anthropic) contributed the criterion from which the slot labelling developed, and checked the proof. Claude Opus~5.6 (Anthropic) checked the proof, carried out the literature search and drafted the manuscript. Claude Opus~5.6 also wrote the formal proof described in Section~\ref{sec:lean}, which uses parts of the Lean proof by J.~Dumas \cite{Dumas}. This preprint has not been peer reviewed. The author takes responsibility for the content.